\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{123551}
\definecolor{link}{HTML}{006464}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Non-degenerate solutions to five-fraction equations in the large-numerator regime},
 pdfauthor={Giedrius Keraitis},pdfsubject={Preprint, version 1.5},
 pdfkeywords={rational zero sums, relative divisors, primitive lattices, Pluecker coordinates}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\ba}{\mathbf a}
\newcommand{\bq}{\mathbf q}
\newcommand{\bc}{\mathbf c}
\newcommand{\eps}{\varepsilon}
\newcommand{\NN}{N_5^{\mathrm{nd}}}
\newcommand{\LL}{\mathcal L}

\DeclareMathOperator{\lcm}{lcm}

\DeclareMathOperator{\spanR}{span_{\mathbb R}}
\allowdisplaybreaks[1]
\title{\vspace{-11mm}\color{ink}\Large\bfseries Non-degenerate solutions to five-fraction equations\\[3pt]
in the large-numerator regime}
\author{\large Giedrius Keraitis\\[-1pt]\small Independent researcher \quad
\href{https://orcid.org/0009-0001-3155-8061}{ORCID 0009-0001-3155-8061}}
\date{\small 23 December 2026 \quad$\cdot$\quad Preprint, version 1.5 \quad$\cdot$\quad version 1.4: \href{https://doi.org/10.5281/zenodo.25451484}{doi:10.5281/zenodo.25451484} \quad$\cdot$\quad concept \href{https://doi.org/10.5281/zenodo.25416606}{doi:10.5281/zenodo.25416606}}
\begin{document}
\maketitle
\begin{abstract}
We count ordered zero sums of five reduced rational numbers with nonzero
numerators of absolute value at most $A$ and positive denominators at most
$Q$. We exclude solutions with a vanishing proper subsum. We prove
$\NN(A,Q)\ll A^4Q(\log 2Q)^{26}$ for $Q^{7/16}\le A\le Q$, including the
endpoint. This gives the upper bound predicted by Bloom and Kuperberg in
this range, up to a power of the logarithm. We separate the ranks of the
short numerator vectors. A general averaging lemma for labelled prime-power
levels controls both the divisors of rank-two minors and the denominators
recovered from differences in the orthogonal lattice in rank three. This
already gives the range $\sqrt Q\le A\le Q$ and a uniform two-term bound.
Below the square root, rank two is the limiting case. There we count pairs
of admissible quadruples of pair factors, whose determinants are divisible
by the remaining pair factors, after a combinatorial choice of a centre.
Combining the estimates with weighted resonance elimination, refined here
in fifth order by adjacent cuts, gives the uniform bound
$O(A^4Q(\log 2Q)^{26}+A^3Q^{17/10})$ for $1\le A\le Q$, and
$A^3Q^{5/3+\varepsilon}$ in the second term for every $\varepsilon>0$.
\end{abstract}
\normalsize

\section{The counting problem and main results}

For integers $Q\ge2$ and $1\le A\le Q$, let $\NN(A,Q)$ count the ordered
pairs $(\ba,\bq)\in\Z^5\times\Z_{>0}^5$ satisfying
\begin{equation}\label{eq:base}
 \sum_{i=1}^5\frac{a_i}{q_i}=0,\qquad
 1\le |a_i|\le A,\qquad q_i\le Q,\qquad \gcd(a_i,q_i)=1
\end{equation}
and the non-degeneracy condition
\begin{equation}\label{eq:nd}
 \sum_{i\in I}\frac{a_i}{q_i}\ne0
 \qquad(\varnothing\ne I\subsetneq [5]),\qquad [5]=\{1,2,3,4,5\}.
\end{equation}
All equalities here are in $\Q$. Repeated denominators, denominators equal
to one and arbitrary prime powers are allowed.

In their work on odd moments of reduced residues and averages of singular
series, Bloom and Kuperberg \cite[Theorem~3]{BK} bound the more inclusive
count with integral total sum by $A^3Q^2(\log 2Q)^{O(1)}$ in order five.
A cancelling pair and a cancelling triple can contribute on that scale.
For the exact equation with \eqref{eq:nd}, their Conjecture~1 predicts
$A^4Q(\log 2Q)^{O(1)}$. We write $\LL=\log(2Q)$.

\begin{theorem}\label{th:main}
Uniformly for $1\le A\le Q$,
\begin{equation}\label{eq:main}
 \NN(A,Q)\ll (A^4Q+A Q^{5/2})\LL^{26}.
\end{equation}
In particular,
\begin{equation}\label{eq:endpoint}
 \NN(A,Q)\ll A^4Q\LL^{26}\qquad (\sqrt Q\le A\le Q).
\end{equation}
The implied constants are absolute.
\end{theorem}

\begin{theorem}\label{th:seven}
Uniformly for $Q^{7/16}\le A\le Q$,
\begin{equation}\label{eq:seven}
 \NN(A,Q)\ll A^4Q\LL^{26}.
\end{equation}
The implied constant is absolute.
\end{theorem}

\begin{corollary}\label{cor:all}
For every $\eps>0$, uniformly for $1\le A\le Q$,
\begin{align}
 \NN(A,Q)&\ll_\eps A^4Q\LL^{26}+A^3Q^{5/3+\eps},\label{eq:uniform}\\
 \NN(A,Q)&\ll A^4Q\LL^{26}+A^3Q^{17/10}.\label{eq:clean}
\end{align}
\end{corollary}

The saving $1/3-\eps$ concerns the second term. Versions 1.2 and 1.3 had
$1/17$ here. Two changes contribute. Appendix~\ref{app:weighted} controls
the fifth-order backward ordering by adjacent cuts, which gives the factor
$(A/Q)^{1/2}$ in \eqref{eq:weighted}. Together with \eqref{eq:main} alone
this gives the saving $3/10-\eps$, with crossover at $A=Q^{2/5}$. For
$A\ge Q^{1/3}$ we instead use the four rank bounds separately, with the
rank-one estimate of Proposition~\ref{prop:one7}; the rank-two bound
$A^2Q^2$ then limits the saving to $1/3$. The first term remains
necessary in the comparison as $A$ approaches $Q$. For example, take a
prime $Q/2<q\le Q$, put all five denominators equal to $q$, choose four
positive numerators at most $Q/10$ and take the fifth to be the negative
of their sum. For $A=Q$, the prime number theorem gives
$\gg Q^5/\log Q$ such solutions. On each range $A\le Q^{1-\eta}$
with fixed $\eta>0$, \eqref{eq:clean} saves a fixed power of $Q$ over
$A^3Q^2$. The full conjecture for $A<Q^{7/16}$ remains open in this
argument.

\paragraph{Relation to earlier bounds.}
The relative-divisor method in \cite{K21} gives, among other estimates,
$O_\eps(A^4 Q^{7/4+\eps})$ and a computer-assisted bound
$O_\eps(A^5 Q^{81/50+\eps})$. That paper also uses the rank of the
short numerator vectors and obtains the conjectured scale at full rank.
The weighted method in \cite[Theorem~1.1]{K24} gives the saving
$(A/Q)^{1/12}$ over $A^3Q^{2+\eps}$. Version~1.1 of that work
\cite{K24b} controls its backward ordering by adjacent cuts.
Appendix~\ref{app:weighted} specializes this to fifth order and proves
\begin{equation}\label{eq:weighted}
 \NN(A,Q)\ll_\eps A^3 Q^{2+\eps}(A/Q)^{1/2}=A^{7/2}Q^{3/2+\eps}.
\end{equation}
This improves on the unrestricted scale away from $A=Q$, but its ratio
to $A^4Q$ contains the factor $(Q/A)^{1/2}$. Our main contribution is
to control the two intermediate ranks using the arithmetic constraints
on the lattice and its orthogonal complement. We prove Theorem~\ref{th:main} independently
of these earlier bounds. Appendix~\ref{app:weighted} gives a self-contained
specialization of the argument of \cite{K24} for the one input
\eqref{eq:weighted} used in Corollary~\ref{cor:all} and in the rank-one
step of Theorem~\ref{th:seven} (Proposition~\ref{prop:one7}).

\paragraph{Version 1.5.} This version changes no statement. Lemma~\ref{lem:average}
is stated for affine forms, which covers all its applications. The count
of directions in Section~\ref{sec:below} is done by dyadic sizes, the centre
lemma has an explicit tie-breaking rule, and several short steps are written
out. Version~1.4 is
\href{https://doi.org/10.5281/zenodo.25451484}{doi:10.5281/zenodo.25451484}.

\paragraph{Proof outline.}
For a fixed denominator tuple put
\[
 D=\lcm(q_1,\ldots,q_5),\quad
 \bc=(D/q_i)_{i=1}^5,\quad
 \Lambda=\{\ba\in\Z^5:\bc\cdot\ba=0\}.
\]
Define $V=\spanR(\Lambda\cap[-A,A]^5)$, $t=\dim V$,
$L=V\cap\Z^5$ and $\Delta=\det L$, the Euclidean covolume in $V$.
The lattice $L$ is primitive, meaning that it contains every integral
point in its real span. It satisfies $L\subseteq\Lambda$.
Only tuples admitting a solution of \eqref{eq:base}--\eqref{eq:nd}
will be called admissible. For these, $1\le t\le4$.
Write $N_t$ for their contribution at rank $t$.
Write $R=D/\Delta$. The four estimates are
\begin{equation}\label{eq:table}
\begin{array}{c|c|l}
t & \text{upper bound for }N_t &\text{principal estimate}\\
\hline
1 & O(AQ^{5/2}\LL^{25}) &\text{denominator product}\\
2 & O(A^2Q^2\LL^{26}) &\text{pair divisors and proportional columns}\\
3 & O(A^3Q^{3/2}\LL^{26}) &\text{successive congruences for differences}\\
4 & O(A^4Q\LL^{26}) &\text{primitive normal vector}
\end{array}
\end{equation}
For small $R$ we group denominator tuples by $D$. For large $R$
we count the possible lattices first in rank two. In rank three we
recover the denominators from a small set of possible differences.
Lemma~\ref{lem:average} controls both counts by averaging the choices
of prime-power levels before summing over lattices or differences.
Section~\ref{sec:below} proves Theorem~\ref{th:seven}. Rank one there uses
the weighted bound of Appendix~\ref{app:weighted} for short primitive
generators. Rank two, which limits the exponent, combines a factorization
for a class of size three, the counting of proportional pairs and, for five
distinct column directions, a count of pairs of quadruples of pair factors.
Rank three uses a divisibility for three distinct dual values and a merged
version of the congruences for differences.

\section{Counting lattices and denominator tuples}\label{sec:pre}

\subsection{Prime-power levels}

For a prime $p\mid D$ let $e_p=\max_i v_p(q_i)$. The maximum occurs at
least twice. Indeed, after multiplication of \eqref{eq:base} by $D$,
a unique maximum would leave a single nonzero term modulo $p$.
Consequently
\begin{equation}\label{eq:D}
 D^2\mid\prod_i q_i,\qquad D\le Q^{5/2}.
\end{equation}
Use the relative divisors of \cite[Appendix~A]{BK}. For $1\le j\le e_p$
form $S_{p,j}=\{i:v_p(q_i)\ge j\}$. For each $S\subseteq[5]$ of
size at least two set
\[
 u_S=\prod_{p\mid D} p^{\#\{j:S_{p,j}=S\}}.
\]
Call $u_S$ the factor with support $S$. At each prime the supports form
a descending chain, possibly with repetitions. Thus
\begin{equation}\label{eq:atoms}
 q_i=\prod_{S\ni i}u_S,\qquad D=\prod_S u_S,\qquad
 \prod_{|S|\ge3}u_S\le\frac{\prod_i q_i}{D^2}\le\frac{Q^5}{D^2}.
\end{equation}
These identities require no pairwise coprimality between factors. Write
\begin{equation}\label{eq:excess}
 E=\frac{\prod_i q_i}{D^2}=\prod_{|S|\ge3}u_S^{|S|-2}.
\end{equation}

Write $d_b(n)$ for the number of ordered factorizations of $n$ into
$b$ positive integers and $\tau=d_2$. There are $2^5-1-5=26$ possible
supports. By \eqref{eq:atoms}, an assignment of the $26$ labelled
factors with product $D$ determines the entire tuple. Thus at most
$d_{26}(D)$ admissible denominator tuples have this $D$. In particular,
\begin{equation}\label{eq:tau}
 \sum_{D\le Q^{5/2}}\frac{d_{26}(D)}D\ll\LL^{26},\qquad
 \sum_{D\le Q^{5/2}}d_{26}(D)\ll Q^{5/2}\LL^{25}.
\end{equation}
The first estimate follows by summing reciprocals independently.
For the second, sum over all but the last factor and use
$\sum_{n\le Y}d_b(n)\le Y(1+\log Y)^{b-1}$ for $Y\ge1$.
We also use $d_b(n)\ll_{b,\eps}n^\eps$ for fixed $b$. Indeed,
$d_b(p^e)\le b^e$ suffices for large $p$ and polynomial growth in $e$
handles the finitely many remaining primes.

\subsection{Primitive lattices}

\begin{lemma}\label{lem:lattice}
For each admissible tuple,
\[
 \#(L\cap[-A,A]^5)\ll A^t/\Delta,\qquad 1\le\Delta\ll A^t.
\]
If $D/\Delta\le B$ on a collection of tuples of rank $t$, its contribution
is $O(A^t B\LL^{26})$.
\end{lemma}
\begin{proof}
Choose $t$ independent vectors of $L$ in the box. Rounding the coefficients
in this real basis shows that every point of $V$ is within Euclidean
distance $t\sqrt5 A/2$ of $L$. The Voronoi cells centred at the points
being counted have disjoint interiors, volume $\Delta$ in $V$, and lie
in a ball in $V$ of radius $O(A)$. This proves the point bound.
The chosen vectors span a sublattice of covolume $O(A^t)$, and
Cauchy--Binet gives $\Delta\ge1$. Finally use
$1/\Delta\le B/D$ and \eqref{eq:tau}.
\end{proof}

We recall two elementary facts about primitive lattices. If the rows
of an integral matrix form a basis of $L$, its vector of maximal minors
is primitive. Indeed, the basis extends to a basis of $\Z^5$ by the
integer elementary divisor theorem, and expansion of the resulting
determinant gives the assertion. This vector determines $V$ as the set
of vectors whose exterior product with the row wedge is zero, hence
determines $L$. Put $L^\perp=V^\perp\cap\Z^5$. The Hodge star sends
the row wedge to a vector spanning the top exterior power of $V^\perp$,
and permutes the integral coordinates up to signs. Both this vector
and the wedge of a basis of $L^\perp$ are primitive, so they agree up to
sign. In particular complementary minors have the same absolute value,
and both lattices have covolume $\Delta$ by Cauchy--Binet.

\begin{lemma}\label{lem:planes}
For $H\ge1$, the number of primitive sublattices of $\Z^5$ of rank two
or three and covolume at most $H$ is $O(H^5\log(2H))$.
\end{lemma}
\begin{proof}
Duality reduces the count to rank two. A shortest nonzero vector $u$
is primitive in the lattice. Extend it to a basis $u,v$ and reduce the
projection of $v$ along $u$ to length at most $\|u\|/2$ by adding a
multiple of $u$. Since $\|v\|\ge\|u\|$, the sine of the angle is at
least $\sqrt3/2$. Thus $\|u\|\|v\|\ll H$. For
$U\le\|u\|<2U$ there are $O(U^5)$ choices of $u$ and
$O((H/U)^5)$ of $v$. Sum over dyadic $1\le U\ll\sqrt H$.
\end{proof}

\begin{lemma}[Divisibility of minors]\label{lem:minors}
Let $B$ be the $t$ by $5$ matrix of a basis of $L$ and let $M_J$
denote the minor on $t$ columns $J$. Then $u_S\mid M_J$ whenever
$S\subseteq J$. In particular, if some such $M_J$ is nonzero, fixing
$L$ leaves $O_\eps(Q^\eps)$ possibilities for $u_S$.
\end{lemma}
\begin{proof}
Suppose $p^r\Vert u_S$, $r>0$. All $r$ levels with support $S$ occur
above every level involving an index outside $S$. Thus $p^r\mid D/q_i$
for $i\notin S$, while some $D/q_j$ with $j\in S$ is a unit modulo
$p^r$. In the relation $B\bc^{\mathsf T}=0$, reduce modulo $p^r$.
Within the columns of $S$ one column is a linear combination of the
others over $\Z/p^r\Z$. The determinant on $J$ therefore vanishes
modulo $p^r$. Multiply over primes. For a nonzero minor,
$1\le |M_J|\le\Delta\ll Q^t$, so the divisor bound applies.
\end{proof}

We use $O_\eps(Q^\eps)$ for any fixed product of divisor bounds and
fixed powers of $\LL$, choosing smaller exponents in the individual
bounds. We use dyadic ranges $H\le\Delta<2H$ with $H$ a power of two.
There are $O(\LL)$ ranges by Lemma~\ref{lem:lattice}.

\subsection{Ranks one and four}

At rank one each tuple contributes $O(A)$ since $\Delta\ge1$.
Use the second sum in \eqref{eq:tau}. At rank
four the primitive vector $\bc$ generates $L^\perp$, since
$\gcd_i(D/q_i)=1$. Thus $\Delta=\|\bc\|\ge D/Q$.
Lemma~\ref{lem:lattice} gives
\begin{equation}\label{eq:14}
 N_1\ll A Q^{5/2}\LL^{25},\qquad N_4\ll A^4 Q\LL^{26}.
\end{equation}

\section{Averaging labelled prime-power levels}\label{sec:average}

The next lemma bounds the total number of factorizations compatible
with divisibility conditions. It allows several labels to select the
same form. In particular no independence of the forms is needed.

\begin{lemma}[Prime-power level averaging]\label{lem:average}
Let $V\ge2$ and let $\mathcal X$ be any subset of
$[-V,V]^m\cap\Z^m$. Take a finite family of integral affine forms
$L_j(x)=\ell_j\cdot x+c_j$ whose coefficients and constant term together
have gcd one (for $c_j=0$ these are the primitive linear forms) such that at every
$x\in\mathcal X$ all values are nonzero and
\[
 M(x)=\prod_j |L_j(x)|\le V^C
\]
for a fixed $C>0$. Let $\mathcal P$ be a partially ordered set of
$K\ge1$ labels. A decoration of a positive integer $n$ assigns to
each $p^a\Vert n$ a weakly descending chain of $a$ labels in
$\mathcal P$. For each prime and each nonempty chain, prescribe one
of the forms independently of $x$ and of any continuation of the chain.

Count a decorated $n$ at $x$ only if, for every $p^a\Vert n$ and
$1\le b\le a$, the form selected by the first $b$ labels at $p$
has value divisible by $p^b$ at $x$. Then
\begin{equation}\label{eq:average}
 \sum_{x\in\mathcal X}\#\{\text{such decorated integers at }x\}
 \ll_{m,K,C} V^m(\log(2V))^K .
\end{equation}
\end{lemma}

\begin{proof}
A chain is determined by the multiplicity of each label, so an integer
$d$ admits at most $d_K(d)$ decorations. Also $n\mid M(x)$ by the
conditions on the full chains. For any fixed decoration of $d\le V$
the last condition at each $p^b\Vert d$ cuts out at most $p^{b(m-1)}$
residue vectors modulo $p^b$. Indeed, either some coefficient of $\ell_j$
is a unit modulo $p$, or $p$ divides all of them but not $c_j$, and then
there is no solution. The Chinese remainder theorem gives at most $d^{m-1}$ residue vectors
modulo $d$. Each has at most $(1+2V/d)^m$ representatives in the box.
Thus any fixed decorated initial product $d\le V$ costs at most
$3^m V^m/d$ points. In particular $n\le V$ contributes acceptably by
$\sum_{d\le V}d_K(d)/d\le (1+\log V)^K$.

For $n>V$ list its prime factors in increasing order with multiplicity,
retaining the order of the labels at each prime. Stop at the first
factor $p$ which makes the running product at least $\sqrt V$.
If $p>\sqrt V$, take $d$ to be the product \emph{before} this step.
At most $2C$ prime factors of $M(x)$, counted with multiplicity,
exceed $\sqrt V$. Each copy can be omitted or assigned a label,
so the remaining choices are bounded in terms of $K,C$. Sum over
$d\le V$ as above. This also covers $d=1$.

Otherwise include the stopping factor in $d$. Then
$\sqrt V\le d\le V$ and $p$ is its largest prime factor. The conditions
on prefixes ensure that the preceding residue count applies even if
only some of the copies of $p$ were retained. Choose the unique
$r\in\{1,2,4,\ldots\}$ for which
\[
 V^{1/(2r)}< p\le z=V^{1/r}.
\]
The remaining factors are at least $p$, hence there are at most $2Cr$
available copies in $M(x)$ of this size. There are at most
$(K+1)^{2Cr}$ continuations for fixed $x,d$ and initial labels.

Fix $B>4C\log(K+1)+2$. For $z\ge e^{2B}$ put $s=B/\log z\le1/2$.
Writing $P^+(d)$ for the largest prime divisor, we obtain
\begin{align}
 \sum_{\substack{\sqrt V\le d\le V\\P^+(d)\le z}}\frac{d_K(d)}d
 &\le V^{-s/2}\prod_{\ell\le z,\ \ell\ {\rm prime}}
       (1-\ell^{s-1})^{-K} \notag\\
 &\ll_{K,B} e^{-Br/2}(\log(2V))^K .\label{eq:rankin}
\end{align}
Here are details of the logarithmic exponent. With $t=1/\log z$,
compare the product to the corresponding partial product for
$\zeta(1+t)^K$. The logarithm of their ratio is at most
\[
 O_K\left(e^B(s+t)\sum_{\ell\le z,\ \ell\ {\rm prime}}
                   \frac{\log\ell}{\ell}\right)=O_{K,B}(1).
\]
Indeed $\ell^{s-1}\le2^{-1/2}$ and
$\ell^s-\ell^{-t}\le e^B(s+t)\log\ell$.
The prime sum is at most $2\log z$, by comparing
$\sum_{\ell\le z,\ \ell\ {\rm prime}}\lfloor z/\ell\rfloor\log\ell$
with $\log(\lfloor z\rfloor!)$. Now $\zeta(1+t)\le1+1/t$.
This proves \eqref{eq:rankin}. Multiplying by the continuation bound
and summing in $r$ costs a bounded factor.

Finally group all $z<e^{2B}$ together. Using $s=1/2$ with the fixed
prime cutoff $e^{2B}$ bounds the sum of $d_K(d)/d$ in this group by
$O_{B,K}(V^{-1/4})$. The number of all decorated divisors of $M(x)$
is at most
\[
 \sum_{a\mid M(x)}d_K(a)=d_{K+1}(M(x))\ll_{K,C} V^{1/8}.
\]
This bounds every continuation, including an unused part of a prime
power. The saving $V^{-1/4}$ therefore suffices. Combining the ranges
proves \eqref{eq:average}.
\end{proof}

\section{Rank two: proportional columns}\label{sec:two}

\begin{proposition}\label{prop:two}
One has $N_2\ll A^2Q^2\LL^{26}$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:lattice} covers $R\le Q^2$. Suppose $R>Q^2$.
Write $b_i\in\Z^2$ for the columns of a
basis matrix $B$ and $m_{ij}=\det(b_i,b_j)$. No column vanishes, since
$L$ contains a vector satisfying \eqref{eq:base}. Group proportional
columns together, allowing either sign. There are at least three classes:
one contradicts rank two, while two independent directions in
$\sum b_i/q_i=0$ would force each class sum to vanish as a vector.
Every row combination, including the admissible numerator, would then
have a vanishing proper subsum.

Abbreviate $u_{\{i,j\}}$ to $u_{ij}$.

\paragraph{A class of size three.}
The only such pattern is $3+1+1$. Label the triple $1,2,3$.
For a primitive $w\in\Z^3$, the rows of $B$ have the form
$(\alpha w,u_4,u_5)$ and $(\beta w,v_4,v_5)$ with integral coefficients.
Indeed their restrictions to the triple span a rational line.
Put $a=\alpha v_4-\beta u_4$, $b=\alpha v_5-\beta u_5$ and $c=m_{45}$.
For $i\le3$ we have $m_{i4}=a w_i$ and $m_{i5}=b w_i$.
All three integers $a,b,c$ are nonzero and bounded in absolute value
by $\Delta$, since the three directions are distinct.

Eliminating the triple from the two row equations gives
$a/q_4+b/q_5=0$. Hence with $g=\gcd(q_4,q_5)$ and $d=\gcd(|a|,|b|)$,
\[
 q_4=g|a|/d,\qquad q_5=g|b|/d.
\]
At each prime the levels common to $q_4,q_5$ give
$g=u_{45}M$, where $M=\prod_{S\supsetneq\{4,5\}}u_S\le E$.
Lemma~\ref{lem:minors} gives $u_{45}\mid c$. Consequently
\[
 D^2 E=\prod_i q_i\le Q^3\Delta^4 M^2,\qquad
 D^2\le Q^3\Delta^4 E\le Q^8\Delta^4/D^2.
\]
This forces $R\le Q^2$, excluding this pattern in the remaining range.

\paragraph{Classes of size at most two.}
Fix $H\le\Delta<2H$. Since $D>Q^2\Delta$, \eqref{eq:D}
and \eqref{eq:atoms} give
\[
 H<Q^{1/2},\qquad \prod_{|S|\ge3}u_S\le E<Q/H^2.
\]
There are $16$ supports of size at least three. Their factors have
$O((Q/H^2)\LL^{15})$ joint choices by the summatory bound for $d_{16}$.
For fixed $L$ let $P(L)$ count the possible assignments of $u_{ij}$
between different classes, subject only to $u_{ij}\mid m_{ij}$ and
pairwise coprimality among these factors. Both restrictions are necessary.
Indeed Lemma~\ref{lem:minors} gives the first, and distinct two-element
supports are incomparable in a chain at any prime.

Hold these assignments and the larger supports fixed.
The remaining factors form at most two disjoint pairs. For a pair
$\{i,j\}$ write $q_i=d_i u_{ij}$ and $q_j=d_j u_{ij}$ with the $d$'s
fixed. Its contribution to the vector equation is
\[
 u_{ij}^{-1}(b_i/d_i+b_j/d_j).
\]
The vector in parentheses cannot vanish for an admissible tuple by
\eqref{eq:nd}. If two pairs remain, the two vectors lie in distinct
directions. The vector equation therefore determines all the remaining
reciprocals uniquely. It remains to show that
\begin{equation}\label{eq:planeaverage}
 \sum_{H\le\det L<2H} P(L)\ll H^5\LL^{11},
\end{equation}
where we sum over the lattices under consideration.

\paragraph{Averaging the nonzero minors.}
Use the reduced basis $u,v$ of Lemma~\ref{lem:planes}. For each dyadic
$U\le\|u\|<2U$ take $W=C_0 H/U$ with an absolute constant $C_0$ large
enough that $W\ge 2U$ and $\|v\|\le W$. We may enlarge both ranges
to coordinate boxes. Separate the finitely many possible patterns of
nonzero minors and let $J$ be the set of pairs with $m_{ij}\ne0$.
For fixed $u$ omit patterns in which a pair in $J$ has $u_i=u_j=0$.
For each remaining pair put
\[
 g_{ij}=\gcd(|u_i|,|u_j|),\qquad
 L_{ij}(v)=(u_i v_j-u_j v_i)/g_{ij}.
\]
Each form is primitive. Split $u_{ij}=a_{ij}b_{ij}$ by taking
$a_{ij}=\gcd(u_{ij},g_{ij})$. Then $a_{ij}\mid g_{ij}$ and
$b_{ij}\mid L_{ij}(v)$, as follows prime by prime. The $b_{ij}$ are
pairwise coprime. Thus their product has a decoration by the pairs
in $J$, with all labels at each prime equal to the unique pair carrying
that prime. Every prefix selects the same form.

On the box of $v$ with the given pattern, all these forms are nonzero
and the product of their absolute values is at most $W^{30}$, since
$|L_{ij}(v)|\le 2W^2$ and $W\ge2$. Lemma~\ref{lem:average} with
at most ten labels bounds the number of choices of $v$ and all
$b_{ij}$ by $O(W^5\LL^{10})$. The choices for $a_{ij}$ cost at most
$\prod_{ij\in J}\tau(g_{ij})$. Their sum over eligible $u$ is $O(U^5)$.
Indeed for nonzero coordinates each individual tenth moment is at most
\[
 O\left(U^5\sum_{d\ge1}\frac{\tau(d)^{10}}{d^2}\right)=O(U^5),
\]
by counting the two coordinates divisible by $d$. Apply H\"older's
inequality, padding with factors one if needed. The $O(U^4)$ vectors
with a zero coordinate cost $O(U^{1/2})$ each by the divisor bound
on the nonzero $g_{ij}$.

The product $U^5W^5$ is $O(H^5)$. Summing over $O(\LL)$ ranges of
$U$ proves \eqref{eq:planeaverage}, since counting the bases can only
overcount the lattices. By Lemma~\ref{lem:lattice} the contribution
for a fixed $H$ is therefore
\[
 \ll \frac{A^2}{H}\, H^5\LL^{11}\,\frac Q{H^2}\LL^{15}
 = A^2 QH^2\LL^{26}.
\]
The dyadic sum of $H^2$ for $H<\sqrt Q$ is $O(Q)$. This proves the
proposition.
\end{proof}

\section{Rank three: differences in the orthogonal lattice}\label{sec:three}

\begin{proposition}\label{prop:three}
One has $N_3\ll A^3Q^{3/2}\LL^{26}$.
\end{proposition}

The vector $\bc$ is primitive, so it extends to a basis $\bc,y$ of
$L^\perp$. Put $x_i=q_i y_i$. For the minors of this basis,
\begin{equation}\label{eq:dual}
 \mu_{ij}=\frac{D}{q_iq_j}(x_j-x_i),\qquad
 |x_j-x_i|\le \frac{Q^2\Delta}{D},\qquad
 \gcd(q_i,q_j)\mid x_j-x_i.
\end{equation}
The inequality uses $|\mu_{ij}|\le\Delta$. The divisibility also
follows directly from the definition of the $x_i$. Adding an integral
multiple of $\bc$ to $y$ translates all $x_i$ by a multiple of $D$.
We count differences relative to a chosen coordinate, so this freedom
has no cost.

Group indices by equality of $x_i$ and let $k$ be the number of classes.
One class would make the basis dependent. For two classes, the identities
$\sum a_i/q_i=\sum x_i a_i/q_i=0$ would force both class sums to
vanish. Thus $k\ge3$. If $i$ is a singleton class then
\begin{equation}\label{eq:single}
 q_i\mid\lcm_{z\ne x_i}|z-x_i|,
\end{equation}
where $z$ runs over the other distinct values. Indeed each prime power
$p^e\Vert q_i$ divides some $q_j$ with $j\ne i$, by the repeated maximum
property. Hence $p^e\mid x_j-x_i$.

\begin{lemma}\label{lem:threeclasses}
If $k=3$, then $D/\Delta\le Q^{3/2}$.
\end{lemma}
\begin{proof}
Both possible patterns, $3+1+1$ and $2+2+1$, contain a singleton,
say index $5$. Translate its value to zero and call the other values
$u,v$. By \eqref{eq:single} and \eqref{eq:dual},
\[
 \frac{D\max(|u|,|v|)}{Q\Delta}\le q_5
 \le\lcm(|u|,|v|)\le |uv|.
\]
For the lower bound use a minor joining index $5$ to a representative
of each other class. Cancelling the larger absolute value yields
\[
 \frac{D}{Q\Delta}\le\min(|u|,|v|)\le\frac{Q^2\Delta}{D},
\]
as required.
\end{proof}

\begin{lemma}[Product of the congruence moduli]\label{lem:levels}
For $3\le j\le5$ put
\[
 g_{ikj}=\gcd(q_i,q_k,q_j)\quad (1\le i<k<j),\qquad
 B_j=\lcm_{i<k<j}g_{ikj}.
\]
Then $B_j\mid q_j$ and $B_3 B_4 B_5=E$.
\end{lemma}
\begin{proof}
The divisibility follows from the definition. Fix a prime $p\mid D$.
At level $\ell$ let $S_{p,\ell}=\{i_1<\cdots<i_s\}$.
Here $s\ge2$ by admissibility. The indices $j$ for which
$p^\ell\mid B_j$ are exactly $i_3,\ldots,i_s$, since $j$ and two
earlier indices must occur at that level. This contributes $s-2$ to
the sum of the three valuations. Summing over levels gives
$\sum_i v_p(q_i)-2v_p(D)=v_p(E)$, including repeated supports.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:three}]
By Lemma~\ref{lem:lattice} it suffices to treat $R>Q^{3/2}$.
Lemma~\ref{lem:threeclasses} excludes $k=3$ here.
For each denominator tuple choose one completion $y$ of $\bc$ to
a basis as above. Put
\begin{equation}\label{eq:X}
 X=\max_{i,j}|x_i-x_j|,\qquad 1\le X\le Q^2/R<Q^{1/2}.
\end{equation}
Fix a dyadic range $H\le\Delta<2H$. Each denominator tuple determines
$L$ for the given $A$, and Lemma~\ref{lem:lattice} counts its numerators.

\paragraph{Four classes.}
After a permutation take $x_1=x_2$ as the origin and write
$z_i=x_i-x_1$. Put $F=\lcm(q_3,q_4,q_5)$. The levels missing
all of $3,4,5$ have exactly the support $\{1,2\}$, so
$h=D/F=u_{\{1,2\}}$. Moreover $h\mid\mu_{34}$, since
\[
 \frac{\mu_{34}}{h}=
 \frac{F}{\lcm(q_3,q_4)}
 \frac{x_4-x_3}{\gcd(q_3,q_4)}\in\Z .
\]
This minor is nonzero, hence $1\le h<2H$.

Use Lemma~\ref{lem:average} on $(z_3,z_4,z_5)$ in the box of radius
$\max(2,\sqrt Q)$, with the six nonzero differences among
$0,z_3,z_4,z_5$ as primitive forms. Their product in absolute value
is bounded by a fixed power of the radius. The $25$ supports other
than $\{1,2\}$ of size at least two label the levels of $F$, ordered by
inclusion. At each prime the omitted levels, if any, occur last.
For each prefix of length $b$ select the lexicographically first pair
in its last support other than the pair $\{1,2\}$. This pair exists
and its two indices have distinct values. The rule depends only on
the labels. Both indices occur in all $b$ levels, so $p^b$ divides
the selected difference by \eqref{eq:dual}.

The lemma bounds the number of triples and decorated $F$ by
$O(Q^{3/2}\LL^{25})$. The labels recover every factor other than $h$.
Adjoining $h$ therefore determines all five denominators without
additional divisor choices. For this $H$ we obtain
\[
 \ll (A^3/H)\, H\, Q^{3/2}\LL^{25}=A^3Q^{3/2}\LL^{25}.
\]
Summing over $H$ costs one further power of $\LL$.

\paragraph{Five classes.}
Set $z_i=x_i-x_1$. These integers are distinct with $z_1=0$ and
$|z_i|<2T$ after fixing $T\le X<2T$ dyadically. Each $q_i$ divides
a nonzero product of at most four differences by \eqref{eq:single}.
Thus each difference tuple allows $O_\eps(Q^\eps)$ denominator tuples.
We first derive a second bound which is effective for small $H$.

Fix $L$. Every three-column minor of its basis matrix is nonzero
by complementary minors and \eqref{eq:dual}. Lemma~\ref{lem:minors}
leaves $O_\eps(Q^\eps)$ joint choices for all factors of support size
two or three. Denote their product at index $i$ by $d_i$ and put
\[
 w_i=u_{[5]\setminus\{i\}},\qquad g=u_{[5]},\qquad
 q_i=d_i g\prod_{j\ne i}w_j .
\]
Writing $b_i$ for the columns of the basis matrix, the vector equation
$\sum_i b_i/q_i=0$ becomes $\sum_i b_iw_i/d_i=0$.
There are $O(Q\LL^2)$ choices of $g,w_1,w_2$ since $gw_1w_2\mid q_3$.
The columns $b_3,b_4,b_5$ are independent, so the equation determines
$w_3,w_4,w_5$. By Lemmas~\ref{lem:planes} and \ref{lem:lattice},
this bounds the contribution at fixed $H$ by
\begin{equation}\label{eq:smallh}
 \ll_\eps (A^3/H)H^5 Q^{1+\eps}=A^3Q^{1+\eps}H^4 .
\end{equation}
We now use the actual diameter $X$ to split the difference count.

\smallskip\noindent\emph{Case A, $E\ge X$.}
First fix dyadic ranges $Y_j\le B_j<2Y_j$ for $j=3,4,5$.
There are $O(\LL^3)$ choices since $B_j\le Q$.
There are $O(T)$ choices for $z_2$. At step $j$, once
$z_1,\ldots,z_{j-1}$ are fixed, each $g_{ikj}$ divides the known
nonzero integer $z_k-z_i$ by \eqref{eq:dual}. The joint number of
choices for these divisors is $O_\eps(Q^\eps)$. Each choice imposes
\[
 z_j\equiv z_i\pmod{g_{ikj}}\qquad(1\le i<k<j).
\]
If consistent, these congruences give one residue class modulo $B_j$
by the generalized Chinese remainder theorem. With
$b_j=\min(Y_j,T)$ the number of choices for $z_j$ is at most
$1+4T/B_j\le5T/b_j$. These bounds are uniform over all earlier choices,
so the number of difference tuples in the fixed ranges is
\[
 \ll_\eps Q^\eps\,\frac{T^4}{b_3 b_4 b_5}.
\]
If any $Y_j\ge T$ the product in the denominator is at least $T$.
Otherwise it equals $Y_3Y_4Y_5>E/8\ge T/8$ by Lemma~\ref{lem:levels}.
Thus the contribution, including the recovery of the five denominators,
is $\ll_\eps (A^3/H)T^3 Q^\eps$. Combining with \eqref{eq:smallh}
and using $T<\sqrt Q$ bounds it by
\[
 \ll_\eps A^3Q^\eps\min\{QH^4,Q^{3/2}/H\}
 \le A^3Q^{7/5+\eps},
\]
where the two bounds agree at $H=Q^{1/10}$.

\smallskip\noindent\emph{Case B, $E<X$.}
For each $i$ there is an endpoint $x_k$ of the diameter with
$|x_i-x_k|\ge X/2$. By \eqref{eq:dual},
$q_iq_k\ge R X/2$, so every $q_i\ge R X/(2Q)$. Consequently
\[
 X>E=\frac{\prod_i q_i}{R^2\Delta^2}
 \ge \frac{R^3X^5}{32Q^5\Delta^2},\qquad
 \Delta>\frac{R^{3/2}X^2}{\sqrt{32}\,Q^{5/2}}
 >\frac{X^2}{\sqrt{32}\,Q^{1/4}} .
\]
Here the unrestricted $O(T^4)$ choices of differences suffice.
Since $H\gg T^2/Q^{1/4}$, their contribution is
\[
 \ll_\eps A^3 Q^\eps T^4/H
 \ll_\eps A^3 Q^{1/4+\eps}T^2
 \le A^3 Q^{5/4+\eps}.
\]
For the five-class count, take a total $\eps=1/20$ after absorbing
all dyadic sums. The contribution is $O(A^3Q^{29/20})$.
Together with the four-class count and the range $R\le Q^{3/2}$
this proves the proposition.
\end{proof}

\section{Combining the estimates}\label{sec:combine}
\begin{proof}[Proof of Theorem~\ref{th:main}]
By \eqref{eq:14} and Propositions~\ref{prop:two} and \ref{prop:three}
the four contributions are bounded, up to a common factor $O(\LL^{26})$,
by
\[
 AQ^{5/2},\qquad A^2Q^2,\qquad A^3Q^{3/2},\qquad A^4Q .
\]
Successive terms have ratio $A/\sqrt Q$. The largest is one of
the two extremes, proving \eqref{eq:main}. For $A\ge\sqrt Q$ it is
$A^4Q$, including equality when $A=\sqrt Q$. This proves
\eqref{eq:endpoint}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:all}]
For $A\le Q^{1/3}$ use \eqref{eq:weighted}, proved in
Appendix~\ref{app:weighted}: since $(A/Q)^{1/2}\le Q^{-1/3}$, it gives
$\NN(A,Q)\ll_\eps A^3Q^{5/3+\eps}$.

For $A\ge Q^{1/3}$ use \eqref{eq:14}, the bounds \eqref{eq:table} for ranks
two to four and Proposition~\ref{prop:one7} for rank one. Divided by
$A^3Q^2$, the contributions of ranks one to three are at most
\[
 \frac{Q^{3/14+\eps}\LL^{25}}{A^2}\le Q^{-19/42+\eps}\LL^{25},\qquad
 \frac{\LL^{26}}{A}\le Q^{-1/3}\LL^{26},\qquad
 Q^{-1/2}\LL^{26},
\]
and rank four gives $A^4Q\LL^{26}$. This proves \eqref{eq:uniform}.
Put $\eps=1/30$, so that $5/3+\eps=17/10$, and note that
$Q^{-1/3}\LL^{26}\ll Q^{-3/10}$ and $Q^{-19/42+1/30}\le Q^{-3/10}$. This proves
\eqref{eq:clean}.
\end{proof}

With \eqref{eq:main} in place of the separate rank bounds, the same
argument balances $A^{7/2}Q^{3/2}$ against $AQ^{5/2}$ at $A=Q^{2/5}$ and
gives the saving $3/10-\eps$.

\paragraph{Scope.}
Theorem~\ref{th:main} alone saves a fixed power over $A^3Q^2$
on $Q^{1/4+\eta}\le A\le Q^{1-\eta}$ for fixed $\eta>0$.
Indeed the two ratios before logarithms are $A/Q$ and $Q^{1/2}/A^2$.
Theorem~\ref{th:seven} extends the range of the conjectured order to
$A\ge Q^{7/16}$. Remark~\ref{rem:limit} explains why $7/16$ is the limit
of the present estimates. Whether it reflects a genuine arithmetic
obstruction is open.
The estimates concern the exact rational equation. Applications to
weighted averages of singular series require further control of
the weights and of other integral sums.

\section{Below the square root: the threshold \texorpdfstring{$7/16$}{7/16}}\label{sec:below}

In this section we prove Theorem~\ref{th:seven}. By \eqref{eq:endpoint} it
suffices to treat
\[
 Q^{7/16}\le A\le \sqrt Q .
\]
We keep the notation of Sections~\ref{sec:pre}--\ref{sec:three}. In
particular $t$ is the rank, $L$ the primitive lattice of covolume $\Delta$,
$R=D/\Delta$ and $\LL=\log(2Q)$. Bounds with $Q^\eps$ hold for every fixed
$\eps>0$. A finite number of such losses and fixed powers of $\LL$ are
merged into one $Q^\eps$, after choosing smaller parameters in the
individual steps. We use them only where a strict power margin remains.
Rank four is already covered by \eqref{eq:14}.

\subsection{Two further facts}

\begin{lemma}[Cut inequality]\label{lem:cut}
For a nonempty proper subset $T\subset[5]$ let $C(T)$ be the product of
the factors $u_S$ with $S$ meeting both $T$ and its complement. Then $C(T)$
is the greatest common divisor of $\lcm_{i\in T}q_i$ and
$\lcm_{i\notin T}q_i$, and
\[
 C(T)\ge \frac{\min_i q_i}{5A}.
\]
\end{lemma}
\begin{proof}
At each prime the number of crossing levels is the smaller of the two
maximal exponents on the two sides, which gives the first claim. The
subsum over $T$ has denominator dividing both least common multiples,
hence dividing $C(T)$. It is nonzero by \eqref{eq:nd} and bounded in
absolute value by $5A/\min_i q_i$.
\end{proof}

We also record a one-form version of Lemma~\ref{lem:average}. Let
$a,b$ be integers with $\gcd(a,b)=1$ and $V\ge2$, and suppose
$|ar+b|\le V^C$ for $|r|\le V$. Then, summing over the integers
$|r|\le V$ with $ar+b\ne0$,
\begin{equation}\label{eq:oneform}
 \sum \tau(|ar+b|)\ll_C V\log(2V).
\end{equation}
Indeed, for each initial divisor $d\le V$ the congruence $d\mid ar+b$ has
at most one residue class modulo $d$, since a prime dividing $d$ and $a$
would divide $b$. The proof of Lemma~\ref{lem:average} with one label uses
only this bound $O(V/d)$ and the size of the values. If the form is not
primitive we first remove the common divisor $g$, paying $\tau(g)$ by
$\tau(mn)\le\tau(m)\tau(n)$.

\subsection{Rank one}

\begin{proposition}\label{prop:one7}
For every $\eps>0$, uniformly for $1\le A\le Q$,
$N_1\ll_\eps AQ^{31/14+\eps}\LL^{25}$. In particular
$N_1\ll A^4Q\LL^{25}$ for $Q^{7/16}\le A\le Q$.
\end{proposition}
\begin{proof}
Let $z$ be a primitive generator of $L$, so $\|z\|=\Delta$. An admissible
numerator vector is an integral multiple of $z$. Hence $z$ itself
satisfies \eqref{eq:base} and \eqref{eq:nd} for the same denominators,
with numerators bounded by $\Delta$. Fix $H\le\Delta<2H$. There are $O(A/H)$
admissible multiples in the box. The pair consisting of $z$ and the
denominators is counted by $\NN(\min(A,\lceil 2H\rceil),Q)$, since the
numerators of $z$ are bounded by $A$ and by $\Delta<2H$. For
$H\le Q^{2/7}$ the weighted bound \eqref{eq:weighted}, proved in
Appendix~\ref{app:weighted}, gives
$O_\eps(Q^{3/2+\eps}H^{7/2})$ such denominator tuples. Together with
the factorization count \eqref{eq:tau},
\[
 N_1(H)\ll_\eps A\min\bigl(Q^{5/2}\LL^{25}/H,\ Q^{3/2+\eps}H^{5/2}\bigr).
\]
The first exponent decreases and the second increases in $H$. With
$H=Q^\beta$ they agree when $5/2-\beta=3/2+5\beta/2$, that is at
$\beta=2/7$. Summing the two geometric series gives
\[
 N_1\ll_\eps AQ^{31/14+\eps}\LL^{25}.
\]
Since $1+3\cdot7/16-31/14=11/112$, the choice $\eps=11/224$ gives
$N_1\ll A^4Q\LL^{25}$ for $A\ge Q^{7/16}$ with an absolute constant.
\end{proof}

The same argument covers every fixed exponent $\log_QA>17/42$, but by
itself it does not remove the factor $Q^\eps$ at $17/42$. In version~1.3,
with the exponent $1/12$ in \eqref{eq:weighted}, this threshold was $97/222$.

\subsection{Rank two}

\begin{proposition}\label{prop:two7}
For $Q^{7/16}\le A\le\sqrt Q$ one has $N_2\ll A^2Q^{15/8}\LL^{26}$.
\end{proposition}

Lemma~\ref{lem:lattice} covers $R\le Q^{15/8}$, so assume $R>Q^{15/8}$.
Put
\[
 f=\log_Q(Q^5/D^2),\qquad \lambda=\log_Q\Delta .
\]
Then $\lambda<5/8-f/2$ and $E\le Q^f$. We work in dyadic classes
$H\le\Delta<2H$ and $B\le Q^f<2B$, and put $H_0=Q^{5/8}B^{-1/2}$, so that
$H\ll H_0$. All dyadic parameters start at one. Capital letters denote
quantities which may be replaced by their dyadic endpoints up to absolute
constants. Let $u,v$ be the reduced basis of Lemma~\ref{lem:planes} with
lengths comparable to $U\ll W$, $UW\asymp H$. Write $b_i=(u_i,v_i)$ for
the columns, $m_{ij}=\det(b_i,b_j)$ and $|m_{ij}|\le\Delta$. As in
Section~\ref{sec:two}, all columns are nonzero and there are at least three
proportionality classes.

\subsubsection{A class of size three}

Let $I=\{1,2,3\}$ be a class. The first three columns are $w_ib$ with one
integral $b\in\Z^2$ and a primitive $w\in\Z^3$. Put $h=\max|w_i|$. All
$w_i$ are nonzero. We have $m_{i4}=aw_i$, $m_{i5}=b'w_i$ and
$m_{45}=c_0$, with $a,b',c_0$ nonzero.

Put $F=\lcm(q_1,q_2,q_3)$, $C=\gcd(F,\lcm(q_4,q_5))$, $v_0=u_{45}$,
$T=u_I$, and $x=u_{23}$, $y=u_{13}$, $z=u_{12}$. Permute $I$ so that $x$
is the smallest of the three. A level is \emph{crossing} if its support
meets both $I$ and $\{4,5\}$. The product of all crossing levels is $C$ by
Lemma~\ref{lem:cut}. Let $G$ be the product of the crossing levels
touching both $4$ and $5$, and $J$ the product of those touching at least
two members of $I$. The same supports may contribute to both $G$ and $J$.
From the definitions of the levels:
\begin{itemize}
\item $D=v_0F$, $F=CTxyz$, $q_4=v_0Ga'$ and $q_5=v_0Gb''$ with
 $\gcd(a',b'')=1$ and $a'b''=C/G$;
\item $P=E/G\ge JT$, since a crossing level with $r$ indices in $I$
 enters $P$ with exponent $r-1$;
\item $q_1q_2q_3\ge CT^3(xyz)^2$, hence $x\le Q^{1/2}C^{-1/6}T^{-1/2}$.
\end{itemize}
From $a/q_4+b'/q_5=0$ we get $(a,b')=s(a',-b'')$ with an integer
$s\ne0$. Hence $h\le h^*=\Delta\sqrt{G/C}$. The determinant with the
fourth column gives
\[
 k=C\sum_{i\in I}\frac{w_i}{q_i}=\pm\frac{c_0}{sv_0},\qquad
 0<|k|\le Z=\Delta/v_0 .
\]
The number $k$ is an integer. Indeed, the first three coordinates of an
admissible vector are $rw_i$ with an integer $r$ coprime to $F$. The
subsum over $I$ has denominator dividing $C$, so $rk$ is an integer, while
the denominator of $k$ divides $F$. In particular $Z\ge1$.

Define $\ell_i=F/(q_ix_i)$, where $(x_1,x_2,x_3)=(x,y,z)$. Thus $\ell_i$
is the product of the crossing levels missing $i$. We obtain
\[
 \ell_1w_1x+\ell_2w_2y+\ell_3w_3z=kTxyz,
\]
\[
 (kTxy-\ell_3w_3)(kTxz-\ell_2w_2)=\ell_2\ell_3w_2w_3+kT\ell_1w_1x^2=N .
\]
If either factor vanished, a sum of two terms of \eqref{eq:base} in $I$
would vanish. Thus $N\ne0$. Once the crossing levels, $v_0$, $T$, $w$, $k$
and $x$ are fixed, at most $2\tau(|N|)$ pairs $y,z$ remain. We count
denominator tuples directly. Their numerators contribute $O(A^2/H)$, and no
count of planes is needed.

\paragraph{Averaging the divisors.}
When $h\ge Q^{1/5}$ apply \eqref{eq:oneform} to $w_2$ in its box of side
comparable to $h$. The coefficients have polynomial size. We have
\[
 \gcd(\ell_2\ell_3w_3,\ kT\ell_1w_1x^2)\mid kT\ell_1w_3 .
\]
Indeed $\gcd(x,\ell_2\ell_3)=1$, since at a prime with pair support
$\{2,3\}$ all other levels contain both $2$ and $3$. If $p\mid q_1$ then
$p\nmid w_1$. If $p\nmid q_1$, every level of $p$ in $C$ touches $2$ or
$3$ and misses $1$, so $v_p(\ell_2\ell_3)\le v_p(\ell_1)$. Summing over the
three coordinates of $w$ and over $k$, and including the choice of $y,z$,
the cost is
\[
 \ll h^3Z\LL^2\tau(\ell_1)\tau(T)\log(2Z).
\]
One $\LL$ comes from \eqref{eq:oneform} and the other from the average of
$\tau(|w_3|)$. We count only those fixed $w_1$ satisfying the required
coprimality, and allow the larger box for $w_2$ after this choice.

\paragraph{Exponents and logarithms.}
Decompose each crossing factor, $T$, $v_0$, $\Delta$ and $h$ dyadically.
Separate ranges for $x$ and $k$ are not needed. Before divisor and
logarithmic factors, one class costs after $A^2$
\[
 \frac{CTv_0h^3Z\,Q^{1/2}C^{-1/6}T^{-1/2}}{\Delta}=Q^{1/2}C^{5/6}T^{1/2}h^3 .
\]
From $q_4q_5=v_0^2CG\ge D^2E/Q^3$ we get $C\ge Q^{3/4}Z^2P$. Also
$\Delta\le Q^{5/8}E^{-1/2}$. Using $h\le h^*$ we obtain
\begin{equation}\label{eq:triple7}
 Q^{1/2}\Delta^3G^{3/2}C^{-2/3}T^{1/2}\le Q^{15/8}Z^{-4/3}P^{-13/6}T^{1/2}.
\end{equation}
When $h<Q^{1/5}$ use $h\le h^*$ for only $5/3$ of the three powers of
$h$. Since $P\ge T$, this gives
\[
 Q^{1/2}\Delta^{5/3}G^{5/6}T^{1/2}h^{4/3}\le Q^{15/8-1/15}.
\] Here the direct bound $\tau(|N|)\ll Q^\eps$ suffices with all
dyadic sums.

For large $h$, the nine crossing supports meeting exactly one member of
$I$ cost nine logarithms for their ranges. Six of them enter $\ell_1$, so
their $\tau$ averages cost up to six further logarithms. The ranges of the
other crossing supports and of $T$, with all their divisor weights, are
summed by geometric series using \eqref{eq:triple7}, since $P\ge JT$. The
factor $Z^{-4/3}$ absorbs $\log(2Z)$. With the two averaging logarithms
and three for $v_0$, $\Delta$ and $h$, the total is $9+6+2+3=20$. This
branch costs $O(A^2Q^{15/8}\LL^{20})$.

\subsubsection{A proportional pair without a class of size three}

Fixing the plane fixes $L$. The factors of supports larger than a pair
have $O(BQ^\eps)$ choices. Pairs between different classes divide nonzero
minors and cost $O(Q^\eps)$. At most two inner pairs of a class remain.
In $\sum_ib_i/q_i=0$ each such pair contributes a nonzero vector of known
direction divided by its unknown factor. A vanishing vector sum on the
pair would contradict admissibility, and the directions of two such pairs
differ. Hence the unknowns are determined.

\paragraph{Two zero coordinates of $u$.}
Let $u_1=u_2=0$. There is no further zero, since the class of size three
is excluded. Put $I=\{3,4,5\}$. Each pair factor between $I$ and
$\{1,2\}$ divides the corresponding $u_j$, $j\in I$, by the reduction of
the relation $\sum_iu_ic_i=0$ modulo its levels. Thus, once $u$ is fixed,
these factors cost $O(Q^\eps)$.

Let $h_j$ be the factor of the pair in $I$ opposite $j$, and put
$P=\prod_jh_j$ and $T=u_I$. The product of all crossing larger supports is
at most $E/T$, hence $C=C(\{1,2\})\ll U^3E/T$. From $D=u_{12}CPT$ and
$u_{12}^2C\le q_1q_2\le Q^2$ we get
\[
 P\gg\frac{D}{QU^{3/2}\sqrt{ET}}\gg Q^{3/2-3f/2}U^{-3/2}.
\]
Fix the larger supports and the crossing pairs. Then $q_j=g_jP/h_j$ with
known $g_j$. The oriented complementary minors of the three columns in
$I$ are $h_j\beta_j$ with integers $\beta_j$. If some pair in $I$ is
proportional, both its $u$ entries are nonzero; this case is treated
below. Assume now that all $\beta_j$ are nonzero. Since
$|\beta_j|\le\Delta/h_j$, the vector $\beta$ has $O(Q^\eps H^3/P)$ choices
in dyadic classes of the $h_j$. We have
\[
 \sum_{j\in I}\frac{u_j}{g_j}h_j=0,\qquad\sum_{j\in I}u_j\beta_jh_j=0 .
\]
If these equations were dependent, $\beta_j$ would be proportional to
$1/g_j$. Then also $\sum_{j\in I}v_j/q_j=0$ by the identity
$\sum_jv_jh_j\beta_j=0$ for oriented minors, which is inadmissible.
Hence the vector $(h_j)_{j\in I}$ is determined up to scale, and positivity with coprimality
determine it uniquely. The minors and $u$ determine the restriction of $v$
to $I$ up to a multiple of $u$. The two remaining coordinates of $v$ cost
$O(W^2)$ and determine the plane together with the previous data. The pair
factor $u_{12}$ is then determined by the equation. After $A^2$ we obtain
\[
 \ll Q^\eps BU^3W^2\frac{H^2}{P}
 \ll Q^{4\lambda+\frac52\log_QU-\frac32+\frac{5f}2+\eps}.
\]
Since $U\ll\sqrt H$, the exponent is at most $57/32-f/8+\eps$.

If there is a second proportional pair inside $I$, its two columns are
multiples $\mu\delta,\mu'\delta$ of a primitive direction
$\delta=(\delta_1,\delta_2)$, with $\delta_1\ne0$ since $u_j\ne0$ on $I$.
Then $|\mu|,|\mu'|\ll\min(U/|\delta_1|,W/|\delta_2|)$, where the second
term is omitted if $\delta_2=0$. In dyadic classes
$|\delta_1|\asymp S_1$, $|\delta_2|\asymp S_2$ there are $O(S_1S_2)$
directions, each with $O((U/S_1)(W/S_2))$ pairs of multiples, since
$\min(a,b)^2\le ab$. This gives $O(UW)$ per class and $O(H\LL^2)$ choices in
total. The remaining column of $I$ costs $O(H)$ and
the first two columns $O(W^2)$. With the denominators we obtain
$O(Q^\eps BH^3/U^2)$ after $A^2$. When $f\ge1/5$, already
$3\lambda+f\le15/8-1/10$. When $f<1/5$, Lemma~\ref{lem:cut} and
$A\le\sqrt Q$ give $U^3E\gg C\ge Q^{1/2-f}E/5$, hence
$U^2\gg Q^{1/3-2f/3}$. With $3\lambda+f<15/8-f/2$ the bound is at most
$Q^{15/8-1/3+f/6+\eps}$, a margin of at least $3/10-\eps$.

\paragraph{At most one zero coordinate of $u$.}
In a chosen proportional pair $1,2$ write
\[
 (u_1,u_2)=t(r,s),\qquad (v_1,v_2)=t'(r,s),
\]
with $r,s$ coprime and nonzero, $t\ne0$ and $\max(|r|,|s|)\asymp Z$.
Then $|t|\ll U/Z$ and $|t'|\ll W/Z$. In fixed classes of $U,W,Z$ the bases
and the pair factors of the nonzero minors have together
\[
 O(H^4\LL^{15})
\]
choices. To see this, write each of the six crossing minors as $r$ or $s$
times $tv_j-t'u_j$. From the corresponding pair factor first remove its
common divisor with $|r|$ or $|s|$. Since pair factors are pairwise
coprime, all these choices together cost at most $d_4(|r|)d_4(|s|)$.
Summing over $r,s$ gives $O(Z^2\LL^6)$.

Fix $t,t'$ and $u_3,u_4,u_5$. From the remaining factors remove their
common divisors with the contents of the corresponding forms. For the
crossing pairs the content is $\gcd(t,t'u_j)$, and for the three inner
pairs it is $\gcd(u_j,u_k)$. A pair with vanishing minor is omitted. The
contents cost on average an absolute constant. Indeed
$\tau(\gcd(t,t'u_j))\le\tau(\gcd(t,t'))\tau(\gcd(t,u_j))$. Every fixed
moment of $\tau$ of each of these and of the inner two-variable common
divisors is $O(1)$ on average over the box. Two simultaneous zeros do
not occur, since $t\ne0$ and $u$ has at most one zero coordinate. For nonzero entries this follows from
$\sum_d\tau(d)^m/d^2<\infty$. If one entry is zero, we use that its range
is at least a constant fraction of the other, which holds when the zero
entry is $t'$ or $u_j$ paired with $t$, and for the inner pairs whose
ranges are equal; then $\tau(n)^m\ll_mn^{1/2}$ suffices. H\"older's
inequality handles the product. Thus $t,t'$ and the three $u$ coordinates
with their contents cost $O((UW/Z^2)U^3)$.

The remaining pair factors are pairwise coprime and divide the
corresponding primitive affine forms in $v_3,v_4,v_5$. For each prime-power
condition either there is no solution or one coefficient of a variable is
invertible. Hence Lemma~\ref{lem:average} applies to these affine forms
with at most nine labels. The values of the
forms have polynomial size in $W$; zero values are excluded by fixing the
proportionality classes in advance. The cost is $O(W^3\LL^9)$. Multiplying
gives the stated bound.

\paragraph{Sum over larger supports.}
There are ten supports of size three, five of size four and one of size
five. The product of the triples is at most $2B$ divided by the square of
the product of the quadruples and the cube of the quintuple. Summing over
the latter by convergent series gives $O(B\LL^9)$ choices. We use this
bound again below.

Including $A^2/H$, one logarithm each for $U$ and $Z$, and summing over
$H\ll H_0$ by a geometric series, we are left with
$A^2Q^{15/8}\LL^{15+9+2}\sum_BB^{-1/2}$. The sum over dyadic $B$ is
bounded. This closes the branch of proportional pairs.

\subsubsection{Five distinct directions: the choice of a centre}

Put $w_{ij}=\log_Qu_{ij}$, $d_i=\sum_{j\ne i}w_{ij}$ and
$p=\sum_{i<j}w_{ij}$. All pairs divide nonzero minors. Hence
\[
 w_{ij}\le\frac58-\frac f2,\qquad 1-f\le d_i\le1,\qquad
 p\ge\frac52-\frac{3f}2,\qquad \sum_i(1-d_i)\le3f .
\]
Indeed $q_i\ge Q^{1-f}E$ while the product of larger supports is at most
$E$, which gives the second inequality. The third follows from $Q^p\ge
D/E$ and the last from $\sum_id_i=2p$.

For a centre $c$ and the four other vertices $i,j,k,l$ write
\[
 e_k=2w_{ck}-d_k,\qquad
 F_{ij}=e_k+e_l+w_{kl}=2w_{ij}+d_c-d_i-d_j-w_{kl}.
\]
The last equality follows by expanding the degrees. We shall choose $c$
so that for all permutations
\begin{equation}\label{eq:centre}
 e_k\le f/2,\qquad F_{ij}\le f/2 .
\end{equation}

\begin{lemma}[Centre]\label{lem:centre}
A centre satisfying \eqref{eq:centre} exists. With the tie-breaking rule
of the proof, the centre and the marked pair are functions of the weights.
\end{lemma}
\begin{proof}
Whenever the proof chooses among several candidates (a centre of minimal
degree, a mutual pair to mark, a heaviest edge), it takes the first one in
a fixed order of the indices and of the pairs. In the first and the last of
the four cases below it takes, among the allowed vertices $c$, one with the
smallest value of $F_{ij}(c)$, again first in the fixed order.

If $f\ge1/4$, first try a centre of minimal degree. Then
$e_k+e_l\le2d_c-d_k-d_l\le0$ and $2w_{ij}+d_c-d_i-d_j\le1/4$. Hence
$F_{ij}\le\min(w_{kl},1/4-w_{kl})\le1/8$. If all $e_k\le f/2$ we keep this
centre. This always succeeds when $f\ge1/2$, since $e_k\le1/4$.

For the remaining cases call a pair \emph{mutual} if its weight exceeds
half the degree of each of its ends. Mutual pairs are disjoint.
\begin{itemize}
\item If $1/4\le f<1/2$ and the first attempt fails, the edge joining the
 initial centre and the violating vertex satisfies $2w>d+f/2$ at both
 ends, so it is mutual. Since mutual pairs are disjoint, the violating
 vertex is unique. We mark this edge.
\item If $f<1/4$, mark any mutual pair. If there is none, take a centre of
 minimal degree. Then all $e_k\le0$, since a violation would give a mutual
 pair.
\end{itemize}

\emph{The case $f<1/4$.} If no pair is marked, we already have a centre
with all $e_k\le0$. If a pair is marked, choose as centre the vertex among
the other three opposite the heaviest edge of their triangle. Again
$e_k\le0$ for all $k$: at the ends of the marked pair by mutuality, and at
the others by maximality of the triangle edge. Any $F_{ij}>f/2$ would now
give $w_{kl}>f/2$ and $2w_{ij}>d_i+d_j-d_c+f\ge\max(d_i,d_j)$, since
$\min(d_i,d_j)+f\ge1\ge d_c$. Hence $ij$ is
mutual. If it is the marked pair, $w_{kl}$ is the largest edge of the
remaining triangle, hence $F_{ij}\le5w_{kl}-d_k-d_l$. A violation would
also give $w_{kl}<9/4-3f/2-d_i-d_j$. Therefore
\[
 F_{ij}<-\tfrac34-\tfrac{15f}2+5(1-d_i)+5(1-d_j)+(1-d_k)+(1-d_l)
 \le-\tfrac34+\tfrac{7f}2\le\tfrac f2,
\]
using that the total deficit is at most $3f$ and each deficit at most $f$.
If $ij$ is another mutual pair, then $kl$ is marked and
$F_{ij}\le1/4+f-(1-f)/2\le f/2$. So there is no violation.

\emph{The case $1/4\le f<1/2$ when the first attempt fails.} Let $i,j$ be
the marked pair and $S$ the remaining triangle. For $k\in S$ put
$r_k=w_{ki}+w_{kj}$ and $R_0=\sum_{k\in S}r_k=d_i+d_j-2w_{ij}$. Write
$\eta=\log_QE$. Every level with at least three indices has at least as
many indices in $S$ as its exponent in $E$. Hence
$\sum_{k\in S}d_k\le3-\eta$. The sum of the deficits of $i$ and $j$ is at
most $f-\eta+2\eta$, since the total loss $\sum_k\log_Q(Q/q_k)$ equals
$f-\eta$. Thus $R_0\ge3/4-\eta\ge3/4-f$.

In the triangle draw an arrow $k\to l$ when $2w_{kl}>d_k+f/2$. At most one
arrow leaves each vertex. We look for $c\in S$ with no incoming arrow and
\[
 F_{ij}(c)=d_c-R_0-w_{kl}\le f/2,\qquad\{k,l\}=S\setminus\{c\}.
\]
\begin{itemize}
\item If there are no arrows, the average of the three $F_{ij}(c)$ is
 $(\sum_{k\in S}d_k-5R_0)/6\le(-3/4+4\eta)/6\le f/2$.
\item If there is a two-way edge $kl$, take the remaining vertex $c$.
 Then $F_{ij}(c)\le\min(1/4+f-w_{kl},\ d_k+d_l-3w_{kl})$. The second bound
 follows from $w_{ck}\le d_k-w_{kl}$ and its analogue for $l$. Since
 $w_{kl}>1/2-f/4$ and $d_k+d_l<4w_{kl}-f$, we get
 $\min(-1/4+5f/4,\ 5/8-3f/2)\le f/2$, using the first bound up to $f=1/3$
 and the second afterwards.
\item If there is a path $k\to l\to m$ through three distinct vertices and
 no two-way edge, take $k$. A cycle of three arrows is impossible, since
 consecutive edges would become strictly heavier. We have
 $d_k<2w_{kl}-f/2$ and $w_{kl}<w_{lm}-f/2$. Hence
 $F_{ij}(k)<w_{lm}-3f/2-R_0\le-1/8-f$.
\item Otherwise there are two vertices $k,l$ without incoming arrows and
 one of them, say $k$, points to $m$. Then
 $w_{kl}<w_{km}-f/2\le5/8-f$. Hence
 $F_{ij}(k)+F_{ij}(l)=2w_{kl}-R_0-r_m\le1/2-f\le f$, and at least one of
 the two works.
\end{itemize}
All $e$ are at most $f/2$, and at both ends of the marked pair they are
less than $-f/2$. It remains to check the other pairs. If a pair contains
only one marked end, the opposite pair contains the other, and the sum of
those two $e$ is at most zero. As for small $f$, a violation would make
the pair mutual although it meets the marked mutual pair. If a pair
contains no marked end, the opposite pair is the marked one, and the same
minimum of two bounds as in the two-way case applies. This proves
\eqref{eq:centre} in the whole range.
\end{proof}

The supplementary script tests the rule of this proof exactly on integer
grids of step $1/8$ and $1/12$ (Section~\ref{sec:supp}). No numerical
experiment is used as proof.

\subsubsection{Counting quadruples of pair factors}

Call the centre $5$. Fix the four other columns of the basis, the six
pair factors not involving the centre, all larger supports, the dyadic
values $H,B,U$ and four dyadic values $Y_i\le x_i=u_{i5}<2Y_i$. Fix also
by which rule of Lemma~\ref{lem:centre} the centre was chosen and which
pair, if any, was marked. Let $\mathcal X$ be the set of all possible
quadruples $x$ in this class and $K=|\mathcal X|$. Each quadruple
determines all denominators and, by the two equations, the fifth column.

Write $q_i=\phi_ix_i$ for the four indices other than the centre, with
$\phi_i$ fixed. If $p_0^a\Vert u_{ij}$, then
$v_{p_0}(\phi_i)=v_{p_0}(\phi_j)=n$, while the other three denominators
have exponent at most $n-a$ by the nesting of supports. In one of the two
basis rows the entry $z_j$ is not divisible by $p_0$, since these rows
produce an admissible numerator vector. The row is chosen from the fixed
columns alone. Then
\[
 z_i\,(\phi_j/p_0^n)\,x_j+z_j\,(\phi_i/p_0^n)\,x_i\equiv0\pmod{p_0^a}.
\]
Both entries of $x$ are units, so the ratio $x_i/x_j$ is fixed and
invertible modulo $p_0^a$. Consequently, for all $x,x'\in\mathcal X$,
\begin{equation}\label{eq:partner}
 u_{ij}\mid x_ix'_j-x_jx'_i .
\end{equation}
If the two quadruples agree in coordinate $i$, this gives
$u_{ij}\mid x'_j-x_j$. If $x$ and $x'$ differ in at least one of the
coordinates $i,j$, the determinant in \eqref{eq:partner} is nonzero,
since both vectors have positive and pairwise coprime coordinates.

\paragraph{Small sets.}
Let $K\le C_0Q^{5/8}/H$ with a sufficiently large absolute constant $C_0$.
The four columns and the six non-central pair factors have together
$O(H^4\LL^6)$ choices. This is the averaging of
Section~\ref{sec:two} applied to four columns. For a given first row $u$
write $g_{ik}=\gcd(|u_i|,|u_k|)>0$, since the corresponding minors are
nonzero. Then $(u_iv_k-u_kv_i)/g_{ik}$ is a primitive integral linear form
in four variables $v$. Split $u_{ik}$ into $\gcd(u_{ik},g_{ik})$ and the
remaining factor, which divides the value of the form. The six remaining
factors are pairwise coprime. Apply Lemma~\ref{lem:average} with six
labels, using at each prime the same pair and form at all levels. The forms
are nonzero and the product of their absolute values is at most
$(2W^2)^6$. Hence $v$ and the remaining factors have $O(W^4\LL^6)$ choices.
The first factors cost at most $\prod\tau(g_{ik})$. When all entries of $u$
are nonzero, each sixth moment summed over $u$ is
$O(U^4\sum_d\tau(d)^6/d^2)=O(U^4)$, and H\"older's inequality over the six
pairs applies. With a zero entry there are $O(U^3)$ vectors, each costing
$O(U^{1/2})$ by the divisor bound. In total this gives $O(U^4W^4\LL^6)$.

By the previous subsection the larger supports have $O(B\LL^9)$ choices.
Together with $A^2/H$, the bound for $K$ and five dyadic sums over $U$ and
the $Y_i$,
\[
 \ll A^2Q^{5/8}\LL^{20}\sum_BB\sum_{H\ll H_0}H^2\ll A^2Q^{15/8}\LL^{21}.
\]

\paragraph{Large sets.}
Let $K>C_0Q^{5/8}/H$. Then each $x$ has at least $K/2$ partners $x'$ that
differ from it in two or more coordinates. Indeed, if only coordinate $k$
varies, the modulus is $\prod_{j\ne k,5}u_{kj}$ by \eqref{eq:partner} and
pairwise coprimality. There are $\ll1+Q^{e_k}\ll Q^{f/2}\le Q^{5/8}/H$
choices by \eqref{eq:centre}. Enlarging $C_0$, the four such exceptions and
$x$ itself cost at most $K/2$.

We now count denominator tuples together with partners. For each tuple
choose one of its classes and bases. Since it has $O(A^2/H)$ numerators
and at least $C_0Q^{5/8}/(2H)$ distinct partners, it suffices to show that
the number of distinct pairs (denominator tuple, $x'$) is
$O(Q^{5/2}\LL^{26})$. Each such pair is then counted with weight
$O(A^2Q^{-5/8})$. No further summation over $H$, $B$, $U$ or the bases is
needed. It suffices to keep the finitely many choices of indices and of the
centre rule.

\paragraph{At least three coordinates differ.}
Then all six determinants \eqref{eq:partner} are nonzero. Once $x,x'$ are
fixed, the six factors have together $O(Q^\eps)$ choices. Write
$M_+=D/Q^p$ for the product of larger supports. Pairs of quadruples in a
dyadic box number $O(Q^{2d_c})$, since both lie in the same box. All dyadic
sums in this paragraph are absorbed into $\eps$.
\begin{itemize}
\item If $f<0.49$, then $Q^{2d_c}M_+\le Q^{2.49}$.
\item If $f\ge0.49$ and the centre of minimal degree was kept, then
 $d_c\le2p/5$. Hence $Q^{2d_c}M_+\le Q^{5/2-f/2-p/5}\le Q^{2.255}$.
\item If $f\ge0.49$ and the initial centre had to be changed, then
 $f<1/2$. Both ends of the marked pair $i,j$ have degree less than
 $5/4-3f/2\le0.515$, and its weight exceeds $1/2-f/4\ge0.375$. Hence
 $w_{ci}+w_{cj}\le d_i+d_j-2w_{ij}<0.28$. The corresponding nonzero
 determinant, of absolute value at most $2Q^{0.28}$, cannot be divisible by
 $u_{ij}>Q^{0.375}$ for large $Q$. This case is empty.
\end{itemize}
Thus $O(Q^{2.49+\eps})$ pairs suffice, with $\eps=1/200$.

\paragraph{Exactly two coordinates differ.}
Let the coordinates $k,l$ differ and $x_i,x_j$ agree. By
\eqref{eq:centre} we obtain the exact product constraint
\begin{equation}\label{eq:twodiff}
 M_+u_{ij}x_ix_jx_k^2x_l^2=DQ^{F_{ij}}\le Q^{5/2}.
\end{equation}
Indeed, the ratio of the left side to $D$ is $x_kx_l$ divided by the
product of the five pair factors among the four non-central indices other
than $ij$. Now fix only $Y_k$ and $Y_l$. For the two fixed coordinates,
$u_{ij}$ and the sixteen larger supports there are at most
\[
 O\bigl(Q^{5/2}\LL^{18}/(Y_k^2Y_l^2)\bigr)
\]
choices by the summatory bound for products of nineteen factors. For the
remaining four values $x_k,x_l,x'_k,x'_l$ and the five pair factors,
$O(Y_k^2Y_l^2\LL^5)$ choices suffice. We give the proof.

Let $a=x'_k-x_k$ and $b=x'_l-x_l$. Both are nonzero, and
\[
 u_{ik}u_{jk}\mid a,\qquad u_{il}u_{jl}\mid b,\qquad
 u_{kl}\mid x_kb-x_la\ne0 .
\]
The first four labels cost at most $d_3(|a|)d_3(|b|)$. Fix $a,b$ and put
$g=\gcd(|a|,|b|)$. The part of the last divisor taken from $g$ has
$\tau(g)$ choices. The remaining part $n$ divides $x_k(b/g)-x_l(a/g)$ and
is coprime to $b/g$. Indeed $n$ divides $u_{kl}$, hence $\gcd(n,x_l)=1$,
and $a/g$, $b/g$ are coprime. If $Y_k\ge Y_l$, fix $x_l$. Each initial
divisor of $n$ fixes one class of $x_k$ modulo itself. The value of the
form is $\ll Y_k^2$, so the proof of \eqref{eq:oneform}, counting only
divisors coprime to $b/g$, gives $O(Y_k\LL)$ choices of $x_k$ and $n$
together. Otherwise interchange $k$ and $l$. Values up to two cost an
absolute constant. Finally
\[
 \sum_{0<|a|\le Y_k,\ 0<|b|\le Y_l}d_3(|a|)d_3(|b|)\tau(g)
 \ll Y_kY_l\LL^4\sum_{d\ge1}\frac{d_3(d)^2}{d^2}\ll Y_kY_l\LL^4,
\]
by expanding $\tau(g)$ over common divisors, using
$d_3(dm)\le d_3(d)d_3(m)$ and the average of $d_3$. Thus the number of all
partners after the two dyadic sums is $O(Q^{5/2}\LL^{18+5+2})$. This
completes the estimate required for large sets and the proof of
Proposition~\ref{prop:two7}.

\subsection{Rank three}

\begin{proposition}\label{prop:three7}
For $Q^{7/16}\le A\le\sqrt Q$ one has
$N_3\ll(A^3Q^{23/16}+A^4Q)\LL^{26}$.
\end{proposition}

By Lemma~\ref{lem:lattice} it remains to treat $R>Q^{23/16}$. We use
\eqref{eq:dual}. The diameter satisfies $X=\max|x_i-x_k|\le Q^2/R\le
Q^{9/16}$. As in Section~\ref{sec:three}, there are at least three
distinct values of $x_i$.

\subsubsection{Three distinct values}

This case holds for all $1\le A\le Q$. Call one singleton class $5$, chosen below, and the
other two classes $I,J$. Choose them with $|I|\ge2$ and
$|x_I-x_5|\ge|x_J-x_5|/2$. For classes $2+2+1$ take the farther pair. For
$3+1+1$ take as $5$ the singleton farther from the triple, and use the
triangle inequality.

Put $F=\lcm_{i\in I}q_i$ and $G=\lcm_{i\in J}q_i$. Every
prime power of $q_5$ also occurs elsewhere, so $D=\lcm(F,G)$. Divide all
26 factors into five groups according to the classes met by their supports.
\[
\begin{array}{llcc}
\text{product}&\text{classes met}&3+1+1&2+2+1\\\hline
P&\text{only }I\text{ or only }J&4&2\\
g&\text{all three}&7&9\\
b&I\text{ and }J\text{ only}&7&9\\
r&I\text{ and }5\text{ only}&7&3\\
s&J\text{ and }5\text{ only}&1&3
\end{array}
\]
The last two columns give the numbers of supports. Then $D=Pgbrs$,
$\gcd(F,G)=gb$ and $q_5=grs$. Write $x_I-x_5=gU$ and $x_J-x_5=gV$. By
\eqref{eq:dual}, taking at each prime the largest admissible exponent,
$r\mid U$ and $s\mid V$. Moreover $\gcd(r,s)=1$ by nesting of supports.

\paragraph{A divisibility.}
Put $m=|U-V|/b$, which is positive since $x_I\ne x_J$. We show that $m$ is an integer dividing $a_5$, hence $1\le m\le A$.
The integral vectors $z$ for which $q_iz_i$ is constant on each class are
parametrized by three integers: the entries in $I$ are $\lambda F/q_i$,
those in $J$ are $\nu G/q_i$, and the last entry is $\xi$. Here
$\gcd_{i\in I}(F/q_i)=\gcd_{i\in J}(G/q_i)=1$, so integrality forces
$\lambda,\nu\in\Z$. In this parametrization $\bc$ and $y$ correspond to
the rows
\[
 (D/F,\ D/G,\ D/q_5)\quad\text{and}\quad(x_I/F,\ x_J/G,\ x_5/q_5),
\]
with the original values of $x$. The rows generate a saturated rank-two
sublattice of $\Z^3$, since every integral point of their real plane maps
to an integral vector in the span of $\bc,y$, whose basis is $\bc,y$.
Hence their cross product is primitive. The vector
\[
 \Bigl(\sum_{i\in I}a_iF/q_i,\ \sum_{i\in J}a_iG/q_i,\ a_5\Bigr)
\]
is orthogonal to both rows and is an integral multiple of this product.
The third coordinate of the primitive product has absolute value
$D|x_I-x_J|/(FG)=|U-V|/b$. Thus $m$ is an integer and divides $a_5\ne0$.

\paragraph{Summation.}
Take $Z\le\max(|U|,|V|)<2Z$ dyadically and fix $i\in I$. By the choice
of $I$ we have $|U|\ge Z/2$, so \eqref{eq:dual} applied to $x_i-x_5$ gives
$R\ll q_iq_5/(gZ)$. Hence one tuple contributes
\begin{equation}\label{eq:three7}
 \ll A^3R/D\ll A^3q_i/(PgbZ).
\end{equation}
Fix the labelled factors of $g$ and $b$, the integer $m\le A$ and the sign.
Then $V=U\pm bm$. The number of $U$ together with the labelled factors of
$r,s$ is $\ll Z\LL^{k_r+k_s}$, where $k_r,k_s$ are the numbers of supports in
the table. This uses a shifted one-variable version of
Lemma~\ref{lem:average}, justified below. Both $U$ and $V$ are nonzero and
bounded by $2Z$ in absolute value.

For the inner supports choose one pair inside $I$ containing $i$. Call its
factor $h$, so that $P=hP'$ and $q_i=hq'_i$. With everything else fixed,
$\sum_{h\le Q/q'_i}q_i/h\le Q$. For the remaining supports in $P'$, $g$
and $b$ sum the reciprocals of the factors up to $Q$, gaining one $\LL$
each. Now \eqref{eq:three7} gives $O(A^4Q\LL^{25})$ for each $Z$. There are
$O(\LL)$ ranges of the diameter, since $X\le Q^2/R$ and $\Delta\ll A^3$
even without a lower bound for $R$. We obtain $O(A^4Q\LL^{26})$.

\paragraph{The shifted averaging.}
In the proof of Lemma~\ref{lem:average} linearity is used to count residues
for a fixed decorated initial divisor $d$. Here the powers of each prime
belong only to $r$ or only to $s$, and their supports form a nested chain.
Every prefix of such a chain selects the same one of the two forms $U$ and
$U\pm bm$. For fixed $p^e$ the divisibility is one residue class of $U$,
so an initial $d$ gives one class modulo $d$. For $d\le2Z$ there are
$O(Z/d)$ choices in the interval. Treat the sets of supports for $r$ and
$s$ as two incomparable parts of the partial order, each keeping its order
by inclusion. The whole labelled product $rs$ divides
$|U(U\pm bm)|\le(2Z)^2$. These are the two properties needed in the proof
of the lemma. From the splitting at the square root to the Rankin bound,
its argument uses only them and the bound $d_k(d)$, $k=k_r+k_s$, for the
number of chains. The proof therefore carries over with the size $2Z$ and
a constant independent of the shift. The forms $U$ and $U\pm bm$ have
leading coefficient one, so this is the affine case of the lemma.

\subsubsection{A lemma on differences}

Suppose there are $k=4$ or $5$ distinct integers $z_1,\ldots,z_k$, one of
them zero, with $|z_i|\le X$ and $1\le X\le Q^2$. Suppose the attached
denominators $q'_i\le Q^2$ have at least two indices at every nonempty
prime level, and $\gcd(q'_i,q'_j)\mid z_i-z_j$. Put $D'=\lcm(q'_i)$ and
$E'=\prod q'_i/(D')^2$. Choose the zero value as the first index and for
$j\ge3$ define
\[
 B_j=\lcm_{i<l<j}\gcd(q'_i,q'_l,q'_j).
\]
Each level contributes once from its third index on, so
$\prod_{j\ge3}B_j=E'$, as in Lemma~\ref{lem:levels}. Fix dyadic ranges for
$X$ and the $B_j$. The second difference has $O(X)$ choices. At each later
step $j$ the common divisors of triples divide known nonzero differences
$z_i-z_l$, so they have $O(Q^\eps)$ joint choices. They determine at most
one residue class of $z_j$ modulo $B_j$, giving $\ll X/\min(X,B_j)$
choices. The number of all difference tuples in these classes is
\begin{equation}\label{eq:difflemma}
 \ll Q^\eps X^{k-1}\Big/\prod_{j\ge3}\min(X,B_j).
\end{equation}
In applying the lemma we first allow all choices of the common divisors and
recover the denominators only after fixing the differences.

\subsubsection{Four distinct values}

Suppose $x_1=x_2$ and put $F=\lcm(q_3,q_4,q_5)$ and $h=D/F=u_{12}$. As in
Section~\ref{sec:three}, $\mu_{34}/h$ is a nonzero integer, so $h\le\Delta$.
Write $J=\Delta/h\ge1$, so that $F=RJ$. Once the differences are fixed,
all factors other than $h$ divide one of the six nonzero differences and
have $O(Q^\eps)$ choices. In dyadic classes of $\Delta$ and $J$ the factor
$h$ has $O(\Delta/J)$ choices.

\paragraph{Merging the pair.}
Put $C=\gcd(\lcm(q_1,q_2),F)=\lcm(q_1,q_2)/h$. This is exactly the cut
product of $\{1,2\}$. In \eqref{eq:difflemma} we use the four denominators
\[
 (C,q_3,q_4,q_5)
\]
and the differences from $x_1$. All levels supported only on $\{1,2\}$
have been removed, and every remaining level meets at least two of the
four merged classes. The pairwise divisibility conditions hold. Indeed, for
$j\in\{3,4,5\}$ and every prime $p$,
\[
 v_p(\gcd(C,q_j))=\max\bigl(v_p(\gcd(q_1,q_j)),\,v_p(\gcd(q_2,q_j))\bigr),
\]
and both $\gcd(q_1,q_j)$ and $\gcd(q_2,q_j)$ divide $x_j-x_1=x_j-x_2$ by
\eqref{eq:dual}. Also $C\le Q^2$, although the first merged denominator may
exceed $Q$. The common multiple is $F$ and
\[
 E'=Cq_3q_4q_5/F^2 .
\]
Every $x_i$ has an endpoint of the diameter at distance at least $X/2$.
Hence $q_i\ge RX/(2Q)$ by \eqref{eq:dual}. Lemma~\ref{lem:cut} and
$A\le\sqrt Q$ give $C\gg RX/Q^{3/2}$, therefore
\[
 E'\gg R^2X^4/(Q^{9/2}J^2).
\]
In \eqref{eq:difflemma} take $C$ as the first denominator; then $B_3$ and
$B_4$ divide the other denominators, which are at most $Q$. We need only
$\prod\min(X,B_j)\ge\min(X,E')$. Multiplying by $O(A^3/\Delta)$ and
$O(\Delta/J)$, the bound apart from $A^3Q^\eps$ is
\[
 \frac{X^3}{J\min(X,E')}\le X^2+\frac{X^3}{J\sqrt{E'}}
 \ll X^2+\frac{Q^{9/4}X}{R}\le2Q^{11/8}
\]
up to an absolute constant, using $J,E'\ge1$. The four-value bound thus
has a strict margin.

\subsubsection{Five distinct values}

Take $q'_i=q_i$ and $z_i=x_i-x_1$. All 26 factors divide known nonzero
differences, so one difference tuple admits $O(Q^\eps)$ denominator tuples.
In this and the next range $q_i\ge RX/(2Q)$, hence
\[
 E\ge R^3X^5/(32Q^5\Delta^2).
\]
If $X<Q^{2/5}$, \eqref{eq:difflemma} and $\prod\min(X,B_j)\ge\min(X,E)$
give, after $A^3Q^\eps$,
\[
 \frac{X^4}{\Delta\min(X,E)}\le X^3+\frac{X^4}{\Delta\sqrt E}
 \ll X^3+\frac{X^{3/2}Q^{5/2}}{R^{3/2}}\ll Q^{6/5},
\]
since $3/5+5/2-69/32<6/5$. If $X\ge Q^{2/5}$, each $B_j\le Q$, hence
$\min(X,B_j)\ge B_j^{2/5}$. Their product gives $E^{2/5}$, and after
$A^3Q^\eps$
\[
 \frac{X^4}{\Delta E^{2/5}}\ll\frac{X^2Q^2}{R^{6/5}\Delta^{1/5}}\le Q^{7/5},
\]
using $X\le Q^{9/16}$, $R>Q^{23/16}$ and $\Delta\ge1$. Both bounds are below
$Q^{23/16}$ with a strict power margin. For all divisor and dyadic costs in
the four- and five-value cases a common $\eps=1/100$ suffices. This proves
Proposition~\ref{prop:three7}.

\subsection{Proof of Theorem~\ref{th:seven} and the limit of the method}

\begin{proof}[Proof of Theorem~\ref{th:seven}]
For $\sqrt Q\le A\le Q$ use \eqref{eq:endpoint}. For
$Q^{7/16}\le A\le\sqrt Q$ combine Propositions~\ref{prop:one7},
\ref{prop:two7} and \ref{prop:three7} with \eqref{eq:14}. Since
$15/8=1+2\cdot7/16$ and $23/16=1+7/16$, every bound is $O(A^4Q\LL^{26})$
in this range.
\end{proof}

\begin{remark}[What limits the exponent]\label{rem:limit}
Rank one allows every fixed exponent $\alpha=\log_QA>17/42$, and rank
three every fixed $\alpha>3/7$. Replacing the threshold by $R>Q^r$ with
$10/7<r\le23/16$, the large four-value bound has exponent $17/4-2r$, the
large-diameter five-value bound $6-16r/5$, and the small-diameter bound
$6/5$; these are below $r$ for $r>17/12$, $r>10/7$ and always. In rank
two with $R>Q^{1+2\alpha}$ we may allow $\Delta$ up to
$Q^{3/2-2\alpha}B^{-1/2}$. The count for a single proportional pair, with
the same information, gives exponent $3(3/2-2\alpha)$ after $A^2$, which
is at most $1+2\alpha$ only when $\alpha\ge7/16$. The same balance appears
in the counting of quadruples. Thus $7/16$ is the limit of the present
estimates. No arithmetic lower bound or optimality of the method is
claimed.
\end{remark}

\subsection{Supplementary finite check}\label{sec:supp}

The script \texttt{check\_v1\_4.py} accompanying this version verifies with
exact rational arithmetic all exponent identities used in this section.
It also tests the centre rule of Lemma~\ref{lem:centre} with integer
weights on grids of step $1/8$ and $1/12$, subject to the constraints
displayed before \eqref{eq:centre}, and confirms \eqref{eq:centre} on
$42{,}681$ and $1{,}185{,}367$ weight configurations respectively. The two
grids may overlap. An earlier, simpler centre rule failed this test: for
$f=5/12$ and edge weights
$(w_{12},w_{13},w_{14},w_{15},w_{23},w_{24},w_{25},w_{34},w_{35},w_{45})
=(0,0,2,5,5,4,0,5,1,1)/12$ the pair $15$ is heavy at both ends, and the
centre $4$ opposite a heaviest triangle edge gives $F_{15}=3/12>5/24$.
This is why the separate arrow argument is used for larger $f$. The test
concerns the weight lemma only; arithmetic realizability of such weights
is not claimed. No numerical experiment is used as proof.

\appendix
\section{The weighted estimate in orders three to five}\label{app:weighted}

For completeness we derive \eqref{eq:weighted} by the low-order
argument of Keraitis \cite[Sections~2--4 and 6]{K24b}. In fifth order the
backward ordering is controlled by adjacent cuts. We give the details because a
tuple satisfying \eqref{eq:nd} can split into several zero sums modulo
one.

\subsection{The weighted count on the circle}

Assume $Q\ge3$ throughout the appendix. The case $Q=2$ follows by
enlarging the absolute constant. For $3\le h\le Q$, put
$B_h(\alpha)=\min(h,\|\alpha\|^{-1})$ on $\T=\R/\Z$, where
$\|\alpha\|$ denotes distance to the nearest integer. For $k=3,4,5$
sum over ordered tuples of nonzero rational classes $\alpha_i\in\T$
with reduced denominators $r_i\le Q$. Require total zero in $\T$ and
no nonempty proper zero subsum in $\T$. We claim that
\begin{equation}\label{eq:Sk}
 S_k=\sum_{\boldsymbol\alpha}\prod_{i=1}^k
     \frac{B_h(\alpha_i)}{r_i}
 \ll_\eps Q^\eps h^{\gamma_k},\qquad
 (\gamma_3,\gamma_4,\gamma_5)=(1,4/3,3/2).
\end{equation}
Use the prime-power levels of \eqref{eq:atoms} on $[k]$ for the
denominators $r_i$. The maximum positive exponent at each prime still
occurs at least twice, as the total is integral.

Fix a vertex order. A factor at vertex $i$ is new if this is its first
occurrence, final if this is its last, and intermediate otherwise.
Write $F_i$ and $E_i$ for the products of new and intermediate factors,
respectively. Empty products equal one. A factor of support size $b$
contributes exponents $2,1,\ldots,1,0$ in order, giving
\begin{equation}\label{eq:weights}
 \prod_i r_i^{-1}=\prod_i(E_i F_i^2)^{-1}.
\end{equation}
At each step retain the previous frequencies and the values and full
supports of all factors encountered so far. We only need to consider
histories which admit a completion.

\begin{lemma}\label{lem:free}
Given the history before $i$, the integer $E=E_i$ is fixed and there
is a fixed $\beta\in\T$ such that, writing $F=F_i$,
\[
 \alpha_i=\beta+b/(EF)\pmod1,\qquad
 F=r'/\gcd(r',E),
\]
where $r'$ is the reduced denominator of $b/(EF)$ in $\T$, with the
zero class given denominator one. For each fixed $F$ there are at most
$d_{2^k}(F)$ assignments to new labelled factors.
\end{lemma}
\begin{proof}
Decompose each rational class into its prime-primary components by the
Chinese remainder theorem. At a prime $p$, represent the component for
vertex $i$ by its finite base-$p$ expansion in $[0,1)$, with digits at
levels $1,\ldots,e$, where $e=v_p(r_i)$. For $e>0$ the last digit is
nonzero. By nesting of level sets, once a level at this vertex is new,
all higher levels are new. The same holds for final levels. The two
types cannot coexist, since a level which is both would be a singleton.

The intermediate levels therefore form an initial segment of length
$d=v_p(E)$ already known from the history. If the remaining levels
are final, their supports and exponents are known, and all later
vertices have $p$-exponent at most $d$. Multiplication by $p^d$
kills the initial digits and the later vertices in the primary
component. Thus the tail of the current expansion is the unique
$\beta_p\in[0,p^{-d})$ satisfying
\[
 p^d\beta_p\equiv -p^d\sum_{j\text{ before }i}\alpha_{j,p}\pmod1 .
\]
This congruence accounts for all carries. Otherwise put $\beta_p=0$.
The sum of these fixed components is $\beta$.
The remaining digits have denominator dividing $EF$. At a prime with
$f=v_p(F)>0$, the last nonzero digit forces $v_p(r')=d+f$.
For $f=0$ one has $v_p(r')\le d$. This proves the recovery formula.
Finally the new labels are among at most $2^k$ subsets, so distributing
their product gives the stated divisor bound.
\end{proof}

\paragraph{One step of summation.}
Suppose $\alpha_i$ is restricted to an arc of length at most
$2\delta$, and $EF^2\ge B\ge1$. The sum of the weights $1/(EF^2)$
over possible next choices, including the new labelled factors, is
\begin{equation}\label{eq:spacing}
 \ll_\eps Q^\eps(\delta+B^{-1}).
\end{equation}
Indeed, for $G\le F<2G$ the free classes for distinct pairs
$(F,b\bmod EF)$ are distinct by Lemma~\ref{lem:free}. Their pairwise
spacing is at least $1/(4EG^2)$ because a difference has denominator
dividing $EF_1F_2$. A translate of the arc therefore contains at most
$O(1+\delta EG^2)$ such classes. For each class and each assignment
to new factors there is at most one next frequency. Apply the divisor
bound to the assignments, divide by $EG^2$, and use $EG^2\ge B/4$
in each nonempty range. Sum over dyadic $G\le Q$.

\subsection{Choosing the order}

Split each distance into the range $\|\alpha_i\|\le h^{-1}$ and dyadic
ranges above it. On each box there are fixed $s_i\in[0,1]$ such that
$\|\alpha_i\|\le h^{-s_i}$ and $B_h(\alpha_i)\le2h^{s_i}$, by taking
$h^{-s_i}$ equal to the upper endpoint. For a fixed order
$v_1,\ldots,v_k$, write $c_i=\log_h(E_iF_i^2)$.
If $s_i-c_i\le u_i$ for fixed $u_i\ge0$ at the first $k-1$ vertices,
the box contributes for this order at most
\begin{equation}\label{eq:box}
 \ll_\eps Q^\eps h^{s_{v_k}+\sum_{j<k}u_{v_j}}.
\end{equation}
At each earlier vertex use \eqref{eq:spacing} with
$\delta=h^{-s_i}$ and $B=\max(1,h^{s_i-u_i})$, then multiply by
$2h^{s_i}$. The last frequency is forced and has only final factors.
Applying the bounds backwards over histories proves \eqref{eq:box}
using \eqref{eq:weights}. The continuation bound is uniform before
the choices in the current step are enlarged.

For a nonempty proper subset $U$ let $G_U$ be the product of factors
meeting both $U$ and its complement. The reduced denominator of
$\sum_{i\in U}\alpha_i$ divides $G_U$. Indeed it divides the least
common multiple on each side, and the number of crossing levels of
each prime is the minimum of the two maximum exponents. The sum is
nonzero in $\T$, so, with $b_U=\min_{i\in U}s_i$,
\[
 G_U^{-1}\le\Big\|\sum_{i\in U}\alpha_i\Big\|
 \le k h^{-b_U}.
\]

Put $a=\min_i s_i$ and place a vertex attaining $a$ last. Construct
the remaining order backwards. If $U$ consists of the $m$ unplaced
vertices, let $c_i(U)$ be the value of $c_i$ if $i$ is placed last
among them. A factor crossing the cut contributes twice its logarithm
to the sum of these candidate values when it meets $U$ once, and
once at each incident candidate when it meets $U$ at least twice.
Thus $\sum_{i\in U}c_i(U)\ge2\log_hG_U\ge2b_U-2\log_h k$.
For $m\ge2$, using $\sum_{i\in U}s_i\le b_U+m-1$, some candidate has
\[
 s_i-c_i(U)\le (m-1-a)/m+2\log_h k .
\]
For $m=1$ the same cut inequality gives a loss at most $2\log_h k$.
Earlier choices cannot change the value assigned to a vertex already
placed. For $k=3,4$, although the order depends on the tuple, the displayed
bounds depend only on the box and position. Sum \eqref{eq:box} over at most
$k!$ orders with these fixed thresholds.

For $k=3,4$ the resulting exponent of $h$ is $(1+a)/2$ and $(7+a)/6$,
since $h^{2(k-1)\log_h k}$ is bounded. The maxima over $0\le a\le1$ are
$1$ and $4/3$.

In fifth order we use adjacent cuts. Put $g(U)=\log_hG_U$ for nonempty
proper $U$, and $g(\varnothing)=g([5])=0$. Write $x_i=\log_hr_i$; since
$r_i^{-1}\le\|\alpha_i\|\le h^{-s_i}$, we have $x_i\ge s_i$. Every factor
has support of size at least two. Checking new, intermediate and final
factors separately, and noting that a factor without $i$ crosses $U$
exactly when it crosses $U\setminus\{i\}$, gives
\[
 c_i(U)=x_i+g(U)-g(U\setminus\{i\}).
\]
Hence a positive loss at the chosen vertex raises the next cut:
$g(U\setminus\{i\})\ge g(U)+(s_i-c_i(U))$.

Place a vertex attaining $a$ last and then, at each step, a candidate of
smallest loss. Write $\ell_m$ for the loss with $m$ unplaced vertices and
$U_m$ for that set. Up to $O(1/\log h)$ in the exponents:
\begin{itemize}
\item $\ell_4\le(3-a)/4$ by the step above. Put $B=a+\ell_4\le(3+3a)/4$.
If $\ell_4>0$, then $g(U_3)\ge g(U_4)+\ell_4\ge B$, since $g(U_4)=x_{v_5}\ge a$.
If $\ell_4=0$, the cut inequality gives $g(U_3)\ge a=B$.
\item If $\ell_3=0$, the total loss is at most $B+(1-a)/2\le(5+a)/4$.
\item If $\ell_3>0$, all three candidates have positive loss. Their sum is
at most $3-2g(U_3)$, so $\ell_3\le1-2B/3$. If moreover $\ell_2=0$, the
total is at most $1+B/3\le(5+a)/4$.
\item If $\ell_3,\ell_2>0$, then $g(U_2)\ge B+\ell_3$ and
$\ell_2\le1-g(U_2)$, so the total is at most $1$.
\end{itemize}
Thus every tuple in a box has an order with total loss at most
$(5+a)/4+C/\log h\le3/2+C/\log h$. Here the order and the losses depend on
the tuple. Fix $\eta>0$, round each loss up to a multiple of $\eta$, and
sort the tuples of the box by their order and their rounded losses. There
are $O_\eta(1)$ classes, and \eqref{eq:box} bounds each by
$Q^{\eps'}h^{3/2+4\eta}$ for every $\eps'>0$. Take $\eta=\eps/8$ and
$\eps'=\eps/4$. Since $h\le Q$, each box contributes $\ll_\eps
 Q^{3\eps/4}h^{3/2}$. There are $O((\log2Q)^5)\ll_\eps Q^{\eps/4}$
dyadic boxes, which proves \eqref{eq:Sk}.

\subsection{Returning to rational zero sums}

Take $h=\max(3,Q/A)$. A nonzero class of denominator $r$ admitting
a representative $a/r$ with $|a|\le A$ satisfies $B_h(\alpha)\ge r/A$
and $B_h(\alpha)\ge2$. The number of representatives is at most
$1+2A/r\le 2A B_h(\alpha)/r$. Therefore a minimal zero-sum block
modulo one of length $k=3,4,5$ has at most
$O_\eps(Q^\eps A^k h^{\gamma_k})$ lifts, summed over the classes
in \eqref{eq:Sk}.

Partition any tuple of \eqref{eq:base}--\eqref{eq:nd} into minimal
zero-sum blocks modulo one. A single block of size five already gives
the desired bound. In a proper partition each block sums to a
\emph{nonzero} integer by \eqref{eq:nd}. A singleton costs $O(A)$.
In a pair the reduced denominators must agree, say $r$, and
$r\mid a+b$ with $0<|a+b|\le2A$. Thus $r\le2A$, and summing
$O(A(1+A/r))$ over $r\le2A$ costs $O(A^2\log(2A))$.
There can be at most one block of size at least three in a proper
partition, with exponent at most $4/3<3/2$ in $h$. Dropping all further
interblock conditions and summing over the finitely many partitions
therefore gives
\[
 \NN(A,Q)\ll_\eps Q^\eps A^5 h^{3/2}
 \ll_\eps Q^\eps A^3 Q^2(A/Q)^{1/2}.
\]
This proves \eqref{eq:weighted}.

\section*{Use of generative AI and verification status}
The author developed this work with substantial assistance from
generative AI in mathematical exploration, drafting, checking arguments
and editing. The checks included AI-assisted adversarial review.
This preprint has not undergone independent human peer review.
The proofs require no computer calculations. A supplementary script tests
exponent identities and the combinatorial centre rule of
Lemma~\ref{lem:centre} on finite grids.

\end{document}